\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in a fixed residue class beyond the square root},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\wh}{\widehat}
\newcommand{\B}{\mathcal B}
\newcommand{\cK}{\mathcal K}
\newcommand{\cH}{\mathcal H}
\newcommand{\cC}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}
\newcommand{\cA}{\mathcal A}

\newcommand{\cG}{\mathcal G}

\newcommand{\cJ}{\mathcal J}

\newcommand{\cR}{\mathcal R}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\wt}{\widetilde}

\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}

\newcommand{\T}{\mathbb T}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\les}{\mathrel{\ll_{\!o}}}
\newcommand{\ph}{\varphi}
\newcommand{\Gowers}{\mathrm U}
\newcommand{\cc}{\mathcal C}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\cond}{\operatorname{cond}}

\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Primes in a fixed residue class\\[3pt]
beyond the square root\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $a$ be a fixed nonzero integer. We give a proof that for
$\eta=2^{-2^{52}}$ and every $A>0$,
\[
 \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
 \max_{2\le y\le x}
 \left|\pi(y;q,a)-\frac{\pi(y)}{\ph(q)}\right|
       \ll_{a,A}\frac{x}{(\log x)^A}.
\]
The moduli have no factorization restriction. The central estimate
concerns $uvn\equiv a\bmod q$ with arbitrary coefficients on
$u,v,n$, with $uv,n,q$ near $\sqrt x$ and both $u$ and $v$
of polynomial size. After removing characters of small conductor
we obtain a power saving.

A common auxiliary prime in two applications of Cauchy's
inequality reduces the weights to four linear forms on one
integer column after a third application. A change of basis
and a shear of its complement reduce this sum to uniformity of
order seven. We approximate the convolution in $uv$ by a sum
of rational phases with slowly varying coefficients. The proof
includes a quantitative version of Pei's bilinear estimate
for the remainder, with three shifts and an elementary proof
of the rational approximation step.
\end{abstract}
\tableofcontents
\clearpage
\section{The fixed class and the central products}\label{sec:question}

For a given nonzero integer $a$, how far can we sum the
absolute errors in the prime number theorem for the classes
$a\bmod q$? The Bombieri--Vinogradov theorem \cite{Bomb,Vino} takes us to
$\sqrt x/(\log x)^{B(A)}$, even if the class is chosen
separately for every $q$. We keep $a$ fixed and take the
level past $\sqrt x$ by a power of $x$.

\begin{thm}\label{th:primes}
Put $\eta=2^{-2^{52}}$. For every fixed
integer $a\ne0$, every $A>0$ and $x\ge3$,
\begin{equation}\label{eq:bv}
 \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
 \max_{2\le y\le x}
 \abs{\pi(y;q,a)-\frac{\pi(y)}{\ph(q)}}
 \ll_{a,A} x(\log x)^{-A}.
\end{equation}
The same bound holds with
$\psi(y;q,a)-y/\ph(q)$ in place of the difference in
\eqref{eq:bv}, where $\psi$ counts with the von Mangoldt weight.
\end{thm}

The maximum is over the endpoint. The Elliott--Halberstam
conjecture \cite{EH} would allow a maximum over all reduced
classes inside this sum and any fixed level $x^\theta$ with
$\theta<1$. Our $\eta$ is small and independent of $A$.
The implied constants may be ineffective through Siegel--Walfisz.

\subsect{The exponent and the earlier proofs}
Starting from our qualitative gain, Li
\cite[Theorem~1.1 and the following remark]{LiFixed} obtained
$2^{-2^{319}}$ and corrected a multiplicity count in the
amplification. Section~\ref{sec:amplification} gives a variant
of his correction. We obtained $2^{-2^{52}}$ in \cite{Shears}
by changing the bilinear estimate in Li's calculation.

Here we give the quantitative proof in one place. We
prove the needed form of Pei's rational approximation
lemma on cubes and follow the constants from the convolution
through the amplification and the passage to primes. The
published results we use include estimates of Fouvry and
Radziwi\l\l, Maynard, Bettin and Chandee, and the classical
large sieve and character sum bounds. We give proofs of all
steps taken from Pei, Li and Thrubwell.

\subsect{A product at the square root}
Consider four primes, each of size $x^{1/4}$. Pair two of
them into $m$ and the other two into $n$. In the congruence
$mn\equiv a\bmod q$ with $q$ just larger than $\sqrt x$,
the choice of $n$ gives at most a bounded number of possibilities
for $m$ in the interval. An interval count with an error of one
per $n$ would use up the entire main term. Our proof keeps
the factorization of $m$ in reserve. We first find an additive
uniformity condition on a weight of $m$ which makes the
\emph{whole count} small. We then split the convolution in
$m$ into a weight with this property and a model for which
we can evaluate the discrepancy separately.

Write $u\sim U$ for $U<u\le2U$. For a unit $b\bmod q$ put
\[
 P_{q,W}(l;b)=\frac{1}{\ph(q)}
   \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le W}}
               \ov{\chi(b)}\chi(l).
\]
Here $\cond(\chi)$ denotes the conductor and all characters
vanish off the units. The term with $W=1$ is the coprime
average. For $R\ge1$ let
\[
 \cR_q(R)=\{a\ov{c}\bmod q: 1\le |a|\le R,\quad
          1\le c\le R,\quad (ac,q)=1\}.
\]
An overline on a residue denotes its inverse, and on a
complex number its conjugate.

Fix a finite list $\mathcal E$ of triples of integers.
Let $\cJ$ be the family of restrictions obtained by putting
each monomial $u^i v^j n^k$, $(i,j,k)\in\mathcal E$, in
an arbitrary interval with either convention on the endpoints.
In particular we can restrict $uv$ or $uvn$, and the
restrictions can be chosen separately for each modulus.

\begin{thm}\label{th:central}
Fix $0<\gamma<1/2$. There exist $\nu,\omega,\kappa,\sigma>0$
depending only on $\gamma$ with the following property.
Let $M=UV$, $Y=\sqrt{MN}$,
\[
   \min(U,V)\ge M^\gamma,\qquad
   Y^{1-\nu}\le M,N\le Y^{1+\nu},\qquad W=M^\omega .
\]
Let $\alpha_u,\beta_v,\xi_n$ be complex coefficients of
modulus at most one, supported on $u\sim U,v\sim V,n\sim N$,
respectively. Then
\begin{equation}\label{eq:central}
 \sum_{q\le Y^{1+\nu}}
 \max_{\substack{b\in\cR_q(Y^\kappa)\\J\in\cJ}}
 \abs{\sum_{(u,v,n)\in J} \alpha_u\beta_v\xi_n
       \big(\ind_{uvn\equiv b\bmod q}-P_{q,W}(uvn;b)\big)}
                       \ll_{\gamma,\mathcal E} Y^{2-\sigma}.
\end{equation}
\end{thm}

For a sequence $f$ on $r\sim R'$ use the interval
Siegel--Walfisz condition
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{r\in I\\(r,h)=1}}
 f(r)\left(\ind_{r\equiv b\bmod d}-\frac{\ind_{(r,d)=1}}{\ph(d)}\right)}
         \ll_A \tau(h)^{B} R'(\log R')^{-A}
\end{equation}
for some fixed $B$, all $A>0$, all $h,d\ge1$, $(b,d)=1$
and intervals $I\subset(R',2R']$.

\begin{cor}\label{cor:sw}
In Theorem~\ref{th:central}, allow the three coefficients
to be bounded by a fixed power of the divisor function of
their arguments. Suppose one satisfies \eqref{eq:sw} on
its own scale. Then \eqref{eq:central} holds with
$P_{q,W}(uvn;b)$ replaced by $\ind_{(uvn,q)=1}/\ph(q)$
and the right side by $O_A(Y^2(\log Y)^{-A})$ for each
$A>0$. Constants may also depend on the fixed parameters
and the constants in the hypotheses.
\end{cor}

The projection is needed for arbitrary coefficients. For instance
a small nonprincipal character on each of $u,v,n$ can have
constant product on the congruence. In the example of four
primes, take $u,v$ to be the first pair and $\xi_n$ to count
the other pair. Small nonprincipal characters then cost
arbitrarily little on a logarithmic scale by Siegel--Walfisz
and the large sieve. Section~\ref{sec:primes} applies the corollary
to the central products. The estimates away from the centre
are used there only for a single fixed $a$.
\subsect{Previous estimates}
Two aspects of \eqref{eq:bv} have usually been separated.
For the work of Bombieri, Friedlander and Iwaniec
\cite{BFI,BFII,BFIII,BFIcorr}, see in particular the estimate
recorded in \cite[Theorem A]{MayI} for all the moduli in a dyadic
interval just beyond $\sqrt x$. The bound depends there on
the distance of the exponent from $1/2$. For a fixed distance
one can obtain arbitrary logarithmic savings by restricting
the moduli or the weights. Examples include the smooth moduli
of Zhang and Polymath \cite{Zhang,Polymath}, the moduli with
a divisor of prescribed size in Maynard \cite{MayI},
the families of Myung \cite[Theorems~1.1 and~1.2]{Myung}
and the multilinear estimates of R.~Li \cite{LiMulti}.

For all moduli, Karalis and Cleveland \cite[Theorem~1.1(b)]{KC}
report a bound of order $\pi(x)(\log x)^{-1/2+\varepsilon}$
on each dyad up to $x^{1-\varepsilon}$. Their range is much
longer. The rate in \eqref{eq:bv} is stronger in our range.
For the maximum over $y$ in \eqref{eq:bv}, our earlier
estimate \cite[Theorem~1.1]{QuotientLaw} gives $o(\pi(x))$
up to $\sqrt x\exp((\log x)^{9/10-\varepsilon})$.

The difference in the product estimates occurs already at
$UV=N=\sqrt x$ with $Q>\sqrt x$. For example, the
nearly balanced estimate in \cite[Theorem~1.7]{Arzeno}
requires the longer of the two factors to exceed $Q$ by
a power of $x$. The three-variable estimate in
\cite[Theorem~1.1]{Levels} requires the product of two
specified lengths to exceed $Q$ by a power of $\log x$.
For lengths $x^{1/4},x^{1/4},x^{1/2}$ the choice of the two
shortest lengths fails this condition. Choosing either of
the other pairs violates the upper bound on their product
in that theorem.

For unequal lengths $x^{1/2-\beta}$ and $x^{1/2+\beta}$,
\cite[Theorem~1.1]{Stepwise} allows all reduced classes
at level $1/2+\rho\beta$ for fixed $0<\rho<1$ and
sufficiently small fixed $\beta>0$ depending on $\rho$.
There the long variable runs over primes.

For balanced products, the estimate in \cite[Theorem~1.1]{Slopes}
assumes, on one coefficient $f$,
\[
   \int_0^1\abs{\sum_m f(m)e(-m\theta)}\,\dd\theta
                         \le x^{0.0001},\qquad e(t)=\exp(2\pi i t).
\]
The central step of \cite[proof of Proposition~2.1]{LiWithdrawn},
a withdrawn preprint of R.~Li, used this estimate without
establishing the displayed hypothesis for the products of primes.
Theorem~\ref{th:central} gives a separate treatment at the
centre with a quantitative gain in the exponent. The proof starts
from the amplification of Duke, Friedlander and Iwaniec
\cite{DFIfr}, described in \cite[Section~1.3]{PascadiFractions}
and adapted to product counts in \cite{Tables}.
In particular we do not need an estimate for the above integral
for the original coefficient.

\subsect{How the four weights get onto one column}
The argument starts in Section~\ref{sec:amplification}.
Take a weight $F(m)$ with small Gowers norm of order seven.
Writing $q_1=gs,q_2=gt$ in the first square introduces the
equation
\[
                  sp-t\ell=rn
\]
with two auxiliary primes $p,\ell$ of size $L$. A second
square gives two copies of this equation. We keep $\ell$
common to the copies. Each gives a pair of arguments of $F$,
say $(m,m_2)$ and $(m',m'_2)$. We obtain integer columns
$X=(m,m')^t$, $B=(b,b')^t$ with
\[
                 \det(X,B)=ad,\qquad d=(r'm-rm')/s.
\]
The shared prime makes $d$ an integer of size at most
$L$ up to small losses. The two other arguments $m_2,m'_2$
are linear forms in $B$. For $M=N=Q=Y$ the number of possible
pairs of columns is at most $O(Y^2L^2)$ for fixed $a$, whereas
the count in the second square has scale $Y^2 L^{3+o(1)}$.
This difference pays for a third square, which removes
$F(m)\ov{F(m')}$ and leaves four forms on $B$.

Section~\ref{sec:bases} treats this sum using bounded bases
as in Thrubwell \cite[Section~4.1]{Thrubwell}. We preserve
the integrality of the second column by a shear whose fractional
part can be read from the first column alone. Two changes of
basis lead to eight linear forms in the plane, accounting for
the order seven. The two-by-two Mellin inverse theorem announced
in \cite[p.~3]{Thrubwell} is not an input.

\subsect{The product coefficient}
We next split $C=\alpha*\beta$, with $*$ denoting Dirichlet
convolution, into a uniform part and a model. The latter is
a sum of rational phases with slowly varying coefficients.
The passage from Fourier to higher uniformity in
Sections~\ref{sec:model}--\ref{sec:uniformity} is based
on Pei \cite{Pei}. The application requires an estimate
for linear forms with a product as common difference, at
orders three through seven. We state it as
Theorem~\ref{th:bil}. Its proof in
Appendices~\ref{sec:boxes}--\ref{sec:products} uses three
independent shifts to take differences in one coordinate.
At order seven this leads to lists of at most $993$ entries
at the points where rational approximation is needed.

Subtracting the model
presents an extra problem, since
we have no expression for it as a short sum of convolutions
of two long sequences. A bound for the mass of its multiplicative
expansion for each divisor allows us to handle it in the Gowers
cubes. Section~\ref{sec:periodic} evaluates its contribution to
\eqref{eq:central} using Bettin and Chandee \cite{BC}.
Sections~\ref{sec:selection}--\ref{sec:primes} give the deduction
for primes, including a shortened selection argument based on
\cite[Sections~6--9]{Profiles}.

Throughout, $e_q(t)=e(t/q)$, $\tau$ is the divisor function and
$\T=\R/\Z$. We use $\les$ for an upper bound up to $Y^{o(1)}$
or the corresponding factor at the stated large scale. Thus
each fixed power of a divisor function of a nonzero integer of
polynomial size is admissible. A small fixed power of $Y$
is always accounted for separately. Power savings may be reduced
to absorb factors $Y^{o(1)}$.

\section{Three applications of Cauchy's inequality}\label{sec:amplification}

For a prime $P_0$ identify an integer function supported on
$(-P_0/2,P_0/2)$ with a function on $\F_{P_0}$ via the centred
representatives. On a finite abelian group $G$ use the normalization
\begin{equation}\label{eq:gowers}
 \norm{f}_{\Gowers^j(G)}^{2^j}
  =\E_{x,h_1,\ldots,h_j\in G}
    \prod_{\omega\in\{0,1\}^j}
      \cc^{|\omega|} f(x+\omega\cdot h),
\end{equation}
where $\cc$ is conjugation. We will apply the following result
to the difference between a convolution and its model.

\Needspace{13\baselineskip}
\begin{prop}\label{prop:raw}
Fix $0<c\le 1/10$ and $C_0>10$. Put
\begin{equation}\label{eq:rawcost}
 \lambda=2^{-27}c,\quad \nu_0=2^{-17}\lambda,\quad
 \kappa_0=2^{-10}\lambda,\quad \sigma_0=2^{-12}\lambda .
\end{equation}
Suppose
\[
  Y^{1-\nu_0}\le M,N,Q\le Y^{1+\nu_0},\quad
  10M<P_0<C_0M,\quad 1\le |a|\le Y^{\kappa_0},
\]
$P_0$ is prime, $a$ is an integer and $F,\xi$ are $1$-bounded
on $m\sim M,n\sim N$, extended by zero. Then
\begin{equation}\label{eq:raw}
 \norm F_{\Gowers^7(\F_{P_0})}\le Y^{-c}
 \ \Longrightarrow\
 S:=\sum_{\substack{q\sim Q\\(q,a)=1}}
 \abs{\sum_{mn\equiv a\bmod q} F(m)\xi_n}
             \ll_{c,C_0} Y^{2-\sigma_0}.
\end{equation}
The parameter $Y$ need not be exactly $\sqrt{MN}$.
\end{prop}

Here is the estimate to which we reduce the proof. The
height of a rational number is the maximum of the absolute
numerator and the positive denominator in lowest terms. Use
Euclidean length on vectors and write $\det(v,w)$ for the
determinant with columns $v,w$.

\begin{lem}\label{lem:column}
Fix $0<c\le 1/10$ and an integer $J\ge1$. Take
$\delta_1=2^{-16}c$ and $\sigma_1=2^{-11}c$. The following holds
for $2\le H_1\le Y^{\delta_1}$. Let
\[
  1\le |D|\le H_1,\quad 1\le m_0\le H_1,\quad
          Y/H_1\le P_0\le YH_1
\]
with $D,m_0$ integral and $P_0$ prime. Let $W(v,w)$ be a
$1$-bounded function of the four residues modulo $m_0$ times
the indicator of an intersection of at most $J$ half-spaces
in $\R^4$, open or closed. The normal vectors have integer
coordinates of modulus at most $H_1$ and the thresholds are
arbitrary. Assume the support imposes
\[
                 Y/H_1\le\norm v\le YH_1,\qquad \norm w\le YH_1 .
\]
Let $\lambda_1,\ldots,\lambda_4$ be pairwise nonproportional
rational linear forms on the plane with coefficient heights
at most $H_1$. Let $f_i$ be $1$-bounded integer functions
supported in $(-P_0/2,P_0/2)$, vanishing on nonintegers.
If $\norm{f_1}_{\Gowers^7(\F_{P_0})}\le Y^{-c}$, then
\begin{equation}\label{eq:column}
 \abs{\sum_{\substack{v,w\in\Z^2\\ \det(v,w)=D}}
        W(v,w)\prod_{i=1}^4 f_i(\lambda_i(v))}
                                      \ll_{c,J}Y^{2-\sigma_1}.
\end{equation}
\end{lem}

We prove the lemma in Section~\ref{sec:bases}. To deduce
Proposition~\ref{prop:raw}, put
\[
 L=Y^\lambda,\qquad H=L^{1/1000},\qquad E=L^{1/100000},\qquad
 \nu_0<\lambda/100000,\qquad \kappa_0<\lambda/1000 .
\]
Thus $|a|\le H$. The choice of powers of two in \eqref{eq:rawcost}
follows the calculation of Li \cite[Proposition~4.1]{LiFixed}.
We give all the size estimates.

\subsect{First square}
Realize the absolute values in $S$ by coefficients $\gamma_q$
of modulus at most one, zero for $(q,a)>1$. For each $n$
insert the average over primes $p\sim L$ coprime to $n$.
Their number is $L^{1+o(1)}$ uniformly in $n$. Group by
$qp\bmod n$. Since $(q,n)=1$ on the support, Cauchy's inequality
over $n$ and the residue gives
\begin{equation}\label{eq:first}
 S^2\les \frac{N^2}{L^2}
 \sum_{n\sim N}\sum_{h\bmod n}
 \abs{\sum_{\substack{q\sim Q,\ p\sim L\ \mathrm{prime}\\
                      qp\equiv h\bmod n,\ (qp,n)=1}}
         \gamma_q\!\!\!\sum_{mn\equiv a\bmod q}F(m)}^2.
\end{equation}
Call the moduli $q_1,q_2$, the primes $p,\ell$ and the
two arguments $m,m_2$. Each sum on $m$ or $m_2$ has
$O(E^2)$ terms. The equality $q_1p=q_2\ell$ costs
$\les NQL E^4$ inside the double sum in \eqref{eq:first},
by the divisor bound. Otherwise $n$ divides a nonzero
difference, so it has $\les1$ choices. The conditions
$p=\ell$ or $(q_1q_2,p\ell)>1$ now cost $\les Q^2 L E^4$
by counting multiples. Discard these cases. Write
\begin{equation}\label{eq:r}
 q_1=gs,\quad q_2=gt,\quad (s,t)=1,\qquad
 sp-t\ell=rn,\qquad 0<|r|\le 4LE^2/g .
\end{equation}
We used $(g,n)=1$. Also $(sp,t\ell)=1$, so $(rn,stp\ell)=1$.
Discarding $g>H$ costs $\les Q^2 L^2 E^4/H$ by summing
$(Q/g)^2$.

We may further impose
\begin{equation}\label{eq:regular}
                         |r|\ge L/H,\qquad (m,r)\le H .
\end{equation}
Indeed, for given $g,s,m$ there are $O(E^2)$ choices of
$n$ by the original congruence, since $(m,gs)=1$. Given also
$\ell,r$, the congruence $sp\equiv rn\bmod\ell$ leaves
$O(1)$ choices for $p$. Then $t$ is fixed, with $O(E^2)$
choices left for $m_2$. There are $\les LE^2/H$ rejected
nonzero $r$, by counting small integers and multiples of
divisors of $m$ larger than $H$. Summing $Q/g$ over $g\le H$
gives a cost $\les QML^2 E^6/H$. Let $\cW$ denote the sum
of the retained terms in the expansion, with their weights.
We have proved
\begin{equation}\label{eq:firstloss}
           S^2/Y^4\les E^{10}/H+
                     E^2|\cW|/(Y^2 L^2).
\end{equation}
\subsect{Second square with a common prime}
For given $s,t$ choose the unique integers $u,v$ with
$su-tv=a$ and $1\le u\le t$. In particular $|v|\ll Q/g$.
Reduction of the two congruences modulo $s,t$, respectively,
using \eqref{eq:r}, gives integers $j,k$ with
\begin{equation}\label{eq:j}
      \ell m=js+rv,\qquad p m_2=kt+ru,\qquad
                  |j|,|k|\ll Lg E^2 .
\end{equation}
For instance $\ell mn\equiv\ell a\bmod s$ and
$rvn\equiv-t\ell v\equiv\ell a\bmod s$. Conversely, for
integral arguments the full congruences are exactly
\begin{equation}\label{eq:lifts}
   g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn.
\end{equation}
Multiplying the two expressions on the right by $s,t$
gives $\ell(mn-a),p(m_2n-a)$, respectively. We do not
assume $(g,st)=1$.

Keep $\ell$ together with $g,s,t$ in Cauchy's inequality.
Write $z=(p,r,j,k)$, with weight
$B_z=F(m)\ov{F(m_2)}$ if all conditions hold, zero otherwise.
Here $n,m,m_2$ are given by \eqref{eq:r} and \eqref{eq:j}.
There are $O(Q^2L)$ outer choices. Hence
\begin{equation}\label{eq:second}
 |\cW|^2\ll Q^2 L\,\cV,\qquad
        \cV=\sum_{g,s,t,\ell}\abs{\sum_z B_z}^2 .
\end{equation}
Use primes on the symbols for the second copy
$z'=(p',r',j',k')$. Both copies have the same $\ell$.
For given $g,s,t,\ell,p$ the number of $n$ is bounded by the
divisor function of $|sp-t\ell|$. Thus there are
$\les Q^2 L^2 E^4$ outer choices together with one $z$ and
$\les Q^2 L^3 E^8\le Y^2 L^3 E^{10+o(1)}$ terms in the expansion.

\subsect{An integral minor}
Define
\begin{equation}\label{eq:minor}
 d=\frac{jr'-j'r}{\ell}=\frac{r'm-rm'}s,\qquad
              b=jt+ru,\qquad b'=j't+r'u .
\end{equation}
The fractions agree by \eqref{eq:j}, so $(s,\ell)=1$
makes $d$ an integer, with $|d|\ll L E^4$. We retain
\begin{equation}\label{eq:transverse}
                |d|>L/H^4,\qquad rk'-r'k\ne0 .
\end{equation}
To see the cost, fix the outer variables and $z$.
For each $d$, the equality $r'm-rm'=sd$ determines $r'$
modulo $|r|/(m,r)\ge L/H^2$. There are $O(H^2 E^2)$
possibilities and each fixes $m'$. There are $O(E^2)$
choices of $n'$ by $m'n'\equiv a\bmod gs$ and $(gs,a)=1$.
Now $p'$ is fixed and there are $O(E^2)$ choices for
$m'_2$. Thus the small $d$, including zero, give
$O(LE^6/H^2)$ choices. If $rk'=r'k$ then
$r p'm'_2=r'p m_2$. Since $(p',r')=1$, the prime $p'$
divides $p m_2$, leaving $\les E^4$ choices by the
divisor estimate above. Writing $\cV_*$ for the retained
sum we obtain
\begin{equation}\label{eq:secondloss}
             |\cV-\cV_*|\les Y^2 L^3 E^{12}/H^2 .
\end{equation}

Set $X=(m,m')^t$, $B=(b,b')^t$. The matrix identity
\[
  \begin{pmatrix}\ell m& b\\ \ell m'& b'\end{pmatrix}
  =\begin{pmatrix}j&r\\j'&r'\end{pmatrix}
    \begin{pmatrix}s&t\\v&u\end{pmatrix}
\]
gives
\begin{align}
  &\det(X,B)=ad,\qquad sb=t\ell m+ar,\qquad
                   sb'=t\ell m'+ar',\label{eq:det}\\
  &s=\frac{r'm-rm'}{d},\quad v=\frac{-j'm+jm'}{d},\quad
  t=\frac{r'b-rb'}{\ell d},\quad
  u=\frac{-j'b+jb'}{\ell d}.\label{eq:recover}
\end{align}
In particular $b,b'\asymp LM$, since $s,t\asymp Q/g$
and $|ar|+|ar'|\ll HLE^2/g=o(t\ell M)$.

\subsect{Third square}
There are $O(Y^2L^2 E^8 H)$ possible matrices $(X,B)$.
Indeed for fixed $X$, put $h=(m,m')$. There are
$O(LE^4 |a|/h)$ nonzero $d$ with $h\mid ad$ in the required
range. Given such a $d$, possible $B$ lie on a progression
of step $X/h$, with $O(Lh)$ points in the box. Sum over $X$
and use $|a|\le H$.

For a fixed matrix, $d$ is determined. A choice
$\pi=(g,\ell,z,z')$ is admissible if \eqref{eq:recover}
and the earlier formulas recover a term of $\cV_*$
satisfying all the conditions. This term is unique. The
two remaining arguments are
\begin{align}
 L_{\pi,1}(B)=m_2&=\frac{b+(k-j)t}{p}
       =\frac{(kr'-rj')b+r(j-k)b'}{p\ell d},\label{eq:lines}\\
 L_{\pi,2}(B)=m'_2&=\frac{b'+(k'-j')t}{p'}
       =\frac{(k'-j')r'b+(jr'-k'r)b'}{p'\ell d}.\notag
\end{align}
The determinant of the two numerator rows is
$\ell d(kr'-rk')\ne0$. Removing $F(m)\ov{F(m')}$ by
Cauchy's inequality gives
\begin{align}
 |\cV_*|^2&\ll Y^2L^2 E^8 H\cU,\label{eq:third}\\
 \cU&=\sum_{X,B}\abs{\sum_{\pi\ \mathrm{admissible}}
       \ov{F(L_{\pi,1}(B))}F(L_{\pi,2}(B))}^2 .\notag
\end{align}
\subsect{How often can a direction recur?}
Fix the matrix $(X,B)$. A prescribed direction for either
form in \eqref{eq:lines} leaves
\begin{equation}\label{eq:multiplicity}
                        \les H^9 E^2
\end{equation}
admissible choices. For the first form, take a primitive
representative $(A,C)$, necessarily of height polynomial in $L$
if a choice exists. We have
\[
  (kr'-rj',r(j-k))=h_0(A,C),\qquad p\ell d m_2=h_0(Ab+Cb')
\]
with $h_0$ a nonzero integer. If $p\nmid h_0$ then $p$
divides the fixed nonzero integer $Ab+Cb'$. If $p\mid h_0$
then $p\mid j-k$ since $(p,r)=1$, so $p\mid b$ by
\eqref{eq:lines}. Thus there are $\les1$ choices for $p$.
Next,
\[
                 s(pm-b)=r(mn-a),\qquad (s,r)=1 .
\]
Hence $r$ divides $pm-b\ne0$, again leaving $\les1$ choices.

Li \cite[Lemma~4.3]{LiFixed} pointed out that fixing
the first direction still leaves a choice for $k'$.
He counts it by the second congruence in \eqref{eq:lifts}
for the primed copy. We count both $k$ and $k'$,
retaining the dependence on $g$ in \eqref{eq:r}.

Fix $g\le H$. Both $r'm\equiv rm'$ and $r'b\equiv rb'$
hold modulo $|d|$. They put $r'$ in at most one class
modulo $|d|/(m,b,d)$. By \eqref{eq:det} and \eqref{eq:regular},
$(m,b)\le |a|(m,r)\le H^2$. Since $|d|>L/H^4$
and $|r'|\le4LE^2/g$, there are
\[
                 O(1+H^6E^2/g)=O(H^6E^2/g)
\]
choices for $r'$. The prime $\ell$ divides
$r'b-rb'=\ell d t\ne0$, leaving $\les1$ choices.
Also $r'\mid p'm'-b'$ leaves $O(H^2)$ choices for $p'$,
since $|r'|/(m',r')\ge L/H^2$.

Now \eqref{eq:recover} gives $s,t$ without using $j,j'$.
These moduli determine $u,v$, and we recover $n,n',j,j'$
from \eqref{eq:r} and \eqref{eq:j}. The congruences
\[
             m_2n\equiv m'_2n'\equiv a\bmod gt
\]
give at most $(1+M/(gt))^2\ll E^4$ pairs $(m_2,m'_2)$,
since $(nn',gt)=1$ and $gt\sim Q$. Each pair determines
$k,k'$ by \eqref{eq:j}. Summing over $g$ gives
\[
     \#\{\pi:\text{first direction prescribed}\}
             \les H^8E^6\sum_{g\le H}1/g\ll H^9E^2 ,
\]
using $E^4\log(2H)\ll H$.
This proves \eqref{eq:multiplicity}. Interchanging the
copies changes the sign of $d$ and proves the other case.

In the expansion of $\cU$ there are $\les Y^2L^3 E^{10}$
matrices counted with one admissible choice, by the count
after \eqref{eq:second}. For each of the four possible
cross-pairings, use \eqref{eq:multiplicity} on the second
choice. The total cost of proportional directions is
\begin{equation}\label{eq:thirdloss}
                       \les Y^2 L^3 E^{12} H^9.
\end{equation}

\subsect{Reading the conditions in the new coordinates}
For the rest of $\cU$ fix $d$ and both choices
$\pi,\wt\pi$. This costs at most $L^{64}$. Indeed there are
$21$ integers including $d$, each of modulus $<L^2$ by
\eqref{eq:r}, \eqref{eq:j} and the bound on $d$. We will sum over $B,X$ with
$\det(B,X)=-ad$. It is important here that no conditions
with large moduli survive on the columns.

First, the formulas \eqref{eq:recover} give $su-tv=a$
by the determinant, separately for both choices.
Requiring $(gst,a)=1$ now ensures $(s,t)=1$. All the
other conditions on $g,s,t$ are size restrictions or
coprimalities with fixed small integers, including $p,p',\ell$.
Integrality of $s,t,u,v$ and of the values in \eqref{eq:r},
\eqref{eq:j} and \eqref{eq:lines} can be tested by
congruences. These formulas are linear once the choices
are fixed, with $n=(sp-t\ell)/r$ and the corresponding
expression for $n'$ used before testing the lifts. The same holds for \eqref{eq:lifts}, which
gives both original congruences, including their common
part. In particular $(n,gst)=1$ is automatic, as is
$(n',gst)=1$. Also $(n,p\ell)=1$ follows from
$rn=sp-t\ell$ and $(sp,t\ell)=1$, and likewise for $n'$.
We allow $p=p'$. The conditions in \eqref{eq:regular}
use only small moduli. Conversely these tests, the size
conditions including $1\le u\le t$, and the conditions
on the choices themselves recover the terms of
\eqref{eq:third} exactly.

Here are explicit bounds on the heights and modulus.
For either choice, put
\[
  D_0=|d\ell r r' p p'|,\qquad
  D_1=D_0|g a p p'\ell r r'|.
\]
All linear expressions for the recovered integers have
denominators dividing $D_0$. Indeed \eqref{eq:recover} uses
$\ell d$, the two values of $n$ require also $r,r'$, and
the two values in \eqref{eq:lines} require $p,p'$.
The divisibilities in \eqref{eq:lifts} and all remaining
coprimalities or gcd tests on recovered integers use moduli
dividing $|g a p p'\ell r r'|$. In particular coprimality
of $q_1q_2$ to $p\ell$ and $p'\ell$ needs only these primes.
Consequently $D_1$ suffices for the periodic conditions.
It is at most $L^{26}$. The coefficients after multiplying
the real inequalities by $D_0$ have modulus at most $L^{32}$,
since before multiplication the numerators in
\eqref{eq:recover}, \eqref{eq:r} after substitution and
\eqref{eq:lines} have degree at most four in the small
integers with a bounded number of terms.

Take the product of the two periods. Lemma~\ref{lem:column}
applies with $v=B,w=X$, $D=-ad$, $H_1=L^{64}$ and an absolute
bound on the number of half-spaces. In fact $b,b'\asymp LM$,
$m,m'\asymp M$ and the four forms on $B$ have distinct
directions. Conjugation preserves the Gowers norm. Since
$64\lambda<\min(\delta_1,\sigma_1/2)$, this part of $\cU$
is $O(Y^{2-\sigma_1/2})$.

Together with \eqref{eq:thirdloss}, \eqref{eq:third},
\eqref{eq:secondloss} and \eqref{eq:second} this gives
\begin{align*}
 \cU&\les Y^2 L^3 E^{12}H^9,\\
 \cV&\les Y^2 L^3(E^{12}/H^2+L^{-1/2}E^{10}H^5),\\
 |\cW|/(Y^2 L^2)&\les E(E^6/H+L^{-1/4} E^5 H^{5/2}).
\end{align*}
The right side of \eqref{eq:firstloss} is therefore
$\les E^{10}/H+E^9/H+L^{-1/4}E^8H^{5/2}$.
Each term saves more than $2\sigma_0$ in the exponent
of $Y$, since $1/1000-10/100000>2^{-11}$. This proves
Proposition~\ref{prop:raw} subject to Lemma~\ref{lem:column}.

\section{Four forms on one column}\label{sec:bases}

We prove Lemma~\ref{lem:column}. For a primitive column $v$
of size $Y$, the possible complements $w$ with $\det(v,w)=D$
are spaced by $\norm v$. Thus even a box of size $Y$ may
contain only one of them. We will create an average over
changes of basis, then remove the complement by Cauchy's
inequality. We count the powers lost at each stage.

First fix the content $h$ of $v$, which divides $D$. Replace
$v$ by $hv_0$ with $v_0$ primitive, $D$ by $D/h$ and the forms
by $h\lambda_i$. The new height parameter can be taken to be
$H=H_1^2$. This includes the lower bound on the length,
the heights of the forms and the coefficients of the
half-spaces. There are $Y^{o(1)}$ choices of $h$.
The functions on $\F_{P_0}$ are unchanged. We prove the
estimate for each such primitive sum.

\subsect{A family of bounded bases}
We follow the lattice construction of
\cite[Section~4.1]{Thrubwell}. Take a prime
$P\in[Y^\rho,2Y^\rho]$, with $\rho=c/128$.
In particular $P>m_0$ and $P>10K H^4$ for the
absolute constant $K$ below. Use the inverse-stable set
\[
  \cG=\{g\in\SL_2(\Q)\setminus\SL_2(\Z):
               Pg\in M_2(\Z),\quad
               \max(\norm g,\norm{g^{-1}})\le K\},
\]
with Euclidean operator norms. For $v$ primitive, call $g$
admissible at $v$ if $v'=gv$ is integral and primitive.
Since $Pg^{-1}$ is integral, once $v'$ is integral we
need only check $v'\ne0\bmod P$. Thus the test and the
number $d(v)$ of admissible choices depend only on $v\bmod P^2$.
Use these same local conditions to define admissibility
and $d(v)$ at all $v\ne0\bmod P$.

We have uniformly
\begin{equation}\label{eq:degree}
                            d(v)\asymp P.
\end{equation}
In fact put $\Gamma=\Z v+P\Z^2$, of index $P$ in $\Z^2$.
Each $\Lambda=g^{-1}\Z^2$ of interest has covolume one
and contains $\Gamma$. Such overlattices correspond to
the $P+1$ lines of the plane $P^{-1}\Gamma/\Gamma$.
Remove $\Z^2$ and the lattice containing $v/P$, excluded
by the local test. An oriented basis of any remaining
lattice gives $g^{-1}$ with $Pg^{-1}$ integral, and hence
$Pg$ integral as well.

At most $O(\epsilon P+1)$ lattices have minimum shorter than
$\epsilon$, for $0<\epsilon<1/3$. Indeed a short vector
$b/P$ has $b\in\Gamma$, $0<\norm b<\epsilon P$, and determines
the line of the lattice. Modulo $P$, $b$ is on the line of
$v$. One coordinate has $O(\epsilon P+1)$ possibilities and
determines the other in the range. If the minimum is at least
$\epsilon$, the lattice has a basis and inverse of bounded
norm in terms of $\epsilon$. Take a shortest vector, of bounded
length by Minkowski, and reduce a complement along it.
For fixed $K$ there are $O_K(1)$ allowed bases per lattice,
since the transition matrices are integral and bounded.
Choosing $\epsilon$ small and then $K$ large proves
\eqref{eq:degree}.

\subsect{Different lattices separate the directions}
Call $v$ separated if no integer vector $u\ne0$ of length
at most $4K H^4$ satisfies $u\cdot v\equiv0\bmod P$.
In a box of radius $O_K(HY)$ the number of unseparated
columns is
\begin{equation}\label{eq:exception}
                      O_K(H^{10}Y^2/P),
\end{equation}
since there are $O_K(H^8)$ possible $u$ and one coordinate
of $v$ is then fixed modulo $P$ by the other.

For a separated $v$ and admissible $g,g'$ with different
lattices, the eight forms
\[
                   \lambda_i g,\quad\lambda_i g'\quad(1\le i\le4)
\]
have distinct directions. Indeed, clear denominators and
reduce each $\lambda_i$ to a primitive integral row $l_i$.
Then $l_i g$ is primitive in the dual $\Lambda^*$ and has
length at most $4K H^4$. The two dual lattices have index $P$
in $\Gamma^*$. Their intersection is $P\Gamma^*$ since the
sum of the original lattices is $P^{-1}\Gamma$. On a common
line, each dual's primitive generator is, up to sign, either
the generator in $\Gamma^*$ or $P$ times that generator.
Thus at least one of the two short rows would be in
$P\Gamma^*$. But this is precisely the set of integral rows
annihilating $v$ modulo $P$, a contradiction.
\subsect{Making the second column integral}
A change preserving the integrality of $v$ need not preserve
that of $w$. For example, take $P$ odd, $D=1$,
$v=(1,P)^t$, $w=(0,1)^t$ and
$g=\left(\begin{smallmatrix}1&1/P\\0&1\end{smallmatrix}\right)$.
Then $gv=(2,P)^t$ and $gw=(1/P,1)^t$. Adding
$\frac{P-1}{2P}gv$ to $gw$ gives $(1,(P+1)/2)^t$.
The correction itself requires no separation condition.

Write $A=Pg$ and $\det(v,w)=D$. For $g$ admissible there
is a unique $0\le z<P$ integral such that
\begin{equation}\label{eq:shear}
            v'=gv,\qquad w'=gw+(z/P)v'\in\Z^2 .
\end{equation}
Indeed, $\det(v',Aw)=PD$ and $v'\ne0\bmod P$, so
$Aw+zv'=0\bmod P$ has a unique solution. Moreover, changing
$w$ to any solution of the determinant equation modulo $P$
adds a multiple of $v$ modulo $P$ to $w$, and $Av=0\bmod P$.
Thus for given $D,g$ we can compute $z$ from $v\bmod P^2$
alone. This also defines $z$ under just the local conditions.

The change preserves $\det(v,w)$. In the reverse direction
$g^{-1}$ is admissible at $v'$, and a unique $z$ in the same
range makes $g^{-1}w'-(z/P)g^{-1}v'$ integral. This is the
original $z$ by uniqueness. For each fixed $v,g$ we have a
bijection of the full sets of integral complements. In
particular, writing $T(v',w')$ for the summand of
\eqref{eq:column}, the sum on primitive first columns equals
\begin{equation}\label{eq:reverse}
 \sum_{\substack{\det(v,w)=D\\v\ \mathrm{primitive}}}
        \ \sum_{g\ \mathrm{admissible\ at}\ v}
                     \frac{T(v',w')}{d(v')}.
\end{equation}
The denominator counts preimages at the \emph{image} column.
No size condition is part of admissibility. By the bounds on
$g,g^{-1}$ and $z/P$, all relevant preimages satisfy
$\norm v,\norm w\ll_K HY$ and $\norm v\gg_K Y/H$.
Each such primitive $v$ has $O_K(H^2)$ possible complements in
the box, since their step is $v$.

\subsect{Removing the complement}
Restrict \eqref{eq:reverse} to these bounds on the preimages.
Take $\alpha=\rho/8$. Retain the residue of $w\bmod m_0$
and round its two real coordinates to a mesh $Y^{1-\alpha}$.
Together these data have $O_K(H^4Y^{2\alpha})$ possible
values $\beta$. Keep the periodic part of $W$ exact. It is
known from $\beta,v,g$ by \eqref{eq:shear}, since $P$ is
invertible modulo $m_0$. Use the rounded values of $w$ only
in the real inequalities on $v',w'$.

This replacement has cost $O(H^3Y^{2-\alpha+o(1)})$.
A change forces an integral image within $O_K(HY^{1-\alpha})$
in value of a boundary form. For any one integral value of a
nonconstant form the number of images in the enlarged box
is $\ll H^2Y^{1+o(1)}$. To verify this, permute rows
and columns if necessary and write the form as
$b x+c' y+d' u+e' v_2$ with $b\ne0$, on a matrix with
rows $(x,y),(u,v_2)$. Put
\[
 X=b^2x+bc'y+bd'u+c'd'v_2,\qquad
 Y'=by+d'v_2,\qquad U=bu+c'v_2 .
\]
This change is injective, $Xv_2-Y'U=\pm b^2D$, and
$X+(be'-c'd')v_2$ is fixed. For each $v_2$ this prescribes
the product $Y'U$. A nonzero product costs a divisor bound.
If it vanishes then $v_2\mid b^2D\ne0$, leaving a divisor
bound on $v_2$ and $O_K(H^2Y)$ choices of the pair since
$|Y'|,|U|\ll_K H^2Y$. This proves
the count. The total preimage weight of any image in
\eqref{eq:reverse} is one, so this bound applies before
rounding as well.
For each $v$, bound the sum on $w$ in absolute value by the
number of complements times the maximum over $\beta$ of the
absolute value of the inner sum. Apply Cauchy's inequality in
$v$, dominate the squared maximum by a sum of squares and
extend by positivity to a box without a primitivity restriction.
For the modified sum $S_*$ this gives
\begin{equation}\label{eq:baseCS}
 |S_*|^2\ll H^6Y^2
  \sum_\beta\ \sum_{\norm v_\infty\ll_K HY}
  \abs{\sum_g c_{\beta,g}(v)
                \prod_{i=1}^4 f_i(\lambda_i(gv))}^2 .
\end{equation}
Set the coefficients to zero when $v=0\bmod P$, and elsewhere
use the local rules for admissibility, $z$ and the degree
$d(v')$. The coefficients have modulus $O(1/P)$ by
\eqref{eq:degree}. On each class of $v\bmod m_0P^3$ they
are constants times indicators of a bounded number of
half-spaces. Indeed $v\bmod P^3$ determines $v'\bmod P^2$.
The normal vectors after clearing denominators have height
$(PH)^{O(1)}$, irrespective of the thresholds.

\subsect{Eight forms}
For fixed $\beta$ the unseparated columns and the pairs of
bases of the same lattice in the expanded square cost together
\[
                        O(H^{10}Y^2/P)
\]
by \eqref{eq:degree}, \eqref{eq:exception} and the bounded
number of bases per lattice. For the other terms fix $g,g'$
and $v\bmod m_0P^3$. Separation is a condition on this residue.
All eight forms have distinct directions over $\F_{P_0}$,
since the rows $P l_i g$ and $P l_i g'$ are integral,
of size $O_K(PH^4)$, and $P^2H^8=o(P_0)$. All the
denominators and factors removed in making the rows
primitive are also prime to $P_0$.

Impose integrality of all eight arguments by linear congruences
and impose membership in $(-P_0/2,P_0/2)$ by inequalities.
These restrictions are exact by the zero extension. On this
support the arguments agree with the forms over $\F_{P_0}$
using inverses of denominators. Partition the box for $v$
into $O_K(H^4)$ rectangles with at most $P_0$ consecutive
integers in each coordinate. On each rectangle the extra
conditions, including the rectangle itself, can be imposed
on $\F_{P_0}^2$ at a total Fourier $\ell^1$ cost
$(\log Y)^{O_J(1)}$. Here are details accounting for
the difference of the moduli.
\begin{itemize}
\item Open a congruence by additive orthogonality at cost one.
For an inequality use the finite Fourier series of an interval
with an integer period larger than twice the range of its
integer linear form on the box. A period of polynomial size
suffices, so this costs $O(\log Y)$ by a geometric sum.
\item Each resulting real linear phase on the rectangle is
a product of two interval-restricted phases on consecutive
representatives. Expanding one of these in characters modulo
$P_0$ costs $O(\log P_0)$, again by the geometric sum.
This handles the rectangle even if its image wraps around.
\end{itemize}

Each character of the plane can be absorbed into two independent
forms other than the first one. The complete average of the
resulting eight factors over $\F_{P_0}^2$ is at most
$\norm{f_1}_{\Gowers^7}$ in absolute value. Indeed, average
over a translation in the kernel of the second form and use
Cauchy's inequality to remove that form. Repeat in the kernels
of the other six. Each kernel maps bijectively to the field
under the first form, so the seven increments there are
independent and uniform, giving \eqref{eq:gowers}. Conjugated
factors in the square obey the same bounds.

There are $O_K(P^8)$ pairs of matrices by the entry bound on
$Pg$ and $m_0^2 P^6$ residue classes. Even dropping the factor
$P^{-2}$ from the coefficients, this gives per $\beta$
a bound $H^8 Y^{2-c+o(1)}P^{14}$ for the remaining terms,
using the $O_K(H^4)$ rectangles and $P_0^2\le H^2Y^2$.
By \eqref{eq:baseCS} and the rounding error, the left side
of \eqref{eq:column} divided by $Y^2$ is
\[
 \ll H^{10}Y^{o(1)}
       \left(Y^{-\alpha}+Y^\alpha(P^{-1}+Y^{-c}P^{14})^{1/2}\right).
\]
We have $H^{10}\le Y^{20\delta_1}$,
$\alpha=c/1024$ and $\alpha-20\delta_1>\sigma_1$.
Both terms in the parentheses are $O(Y^{-\alpha})$,
which proves Lemma~\ref{lem:column}.

\section{A model for a convolution}\label{sec:model}

A bilinear convolution may have large Fourier coefficients near
small rationals. We retain those frequencies while averaging in
the logarithm of the variable. This gives two descriptions of
the same function. The additive one will be useful in the
progressions. In the multiplicative one we will have a bound
on the total mass for each divisor separately.

Throughout Sections~\ref{sec:model}--\ref{sec:uniformity}
the scale $X$ denotes the length of the convolution. We will
take $X=M$ in Theorem~\ref{th:central}. Let
\[
  C(n)=\sum_{uv=n}\alpha_u\beta_v,\qquad
  u\sim U,\quad v\sim V,\quad UV=X,\quad
  \min(U,V)\ge X^\gamma
\]
with $|\alpha_u|,|\beta_v|\le X^{o(1)}$. Fix $s\ge2$,
$D_s=2^s$ and
\begin{equation}\label{eq:modelrange}
 0<b_0<\min\{\gamma/10,1/(100D_s)\},\qquad R=X^{b_0},\qquad T=R^2.
\end{equation}
Let $\Psi\in C_c^\infty((1/2,5))$ be one on $[1,4]$,
$W_0\in C_c^\infty((-1,1))$ with $W_0(0)=1$, and put
\[
 K(w)=\int_{-1}^1 W_0(t)e(tw)\,\dd t,\qquad K_T(w)=T K(Tw).
\]
Write $\mathfrak c_j(n)=\sum_{h\bmod j}^{*} e_j(hn)$ for the Ramanujan
sum, where the star restricts to the units. For $n>0$ define
\begin{equation}\label{eq:model}
 G(n)=\Psi(n/X)\sum_{j\le R}\sum_{y\ge1}
       \frac{C(y)}{y} \mathfrak c_j(n-y) K_T(\log(n/y)),
\end{equation}
and set $G(n)=0$ for $n\le0$. Use
$\widehat f(\theta)=\sum_n f(n)e(-n\theta)$ on $\T$.

\begin{prop}\label{prop:model}
For any prime $1000(s+1)X<P_0<2000(s+1)X$ we have
\begin{align}
  \norm G_\infty &\le X^{o(1)},&
  \norm{\widehat C-\widehat G}_\infty
                      &\le X^{1+o(1)}R^{-1/2},\label{eq:basicmodel}\\
  \norm{C-G}_{\Gowers^s(\F_{P_0})}&\ll X^{-c_s}\label{eq:modelU}
\end{align}
where $c_s=c_s(s,b_0)>0$ is given by \eqref{eq:modelcost}
below. All three estimates hold
on restricting both functions to an arbitrary interval,
with an additional factor $O_s(\log X)$ allowed in
\eqref{eq:modelU}.
\end{prop}

We prove \eqref{eq:basicmodel} in this section. The proof of
\eqref{eq:modelU} in the next two sections uses the
bilinear estimate proved in Appendices~\ref{sec:boxes}--\ref{sec:products}. The interval assertion follows
by expanding the indicator on the support in additive
characters, at cost $O(\log X)$ in Fourier $\ell^1$ or $L^1$.
Modulation preserves $\Gowers^s$ for $s\ge2$.

\subsect{Fourier approximation}
For $X\le y\le 4X$ set
\[
 D_y(\theta)=\frac1y\int_0^\infty
       \Psi(v/X)K_T(\log(v/y))e(-\theta v)\,\dd v,\qquad
 E_y(\theta)=e(y\theta)D_y(\theta).
\]
For every fixed integer $B\ge1$ we have
\begin{align}
 |D_y(\theta)|&\ll_B (1+X|\theta|/T)^{-B},\notag\\
 |E_y(\theta)|+y|\partial_y E_y(\theta)|&\ll1,\qquad
 E_y(\theta)=1+O((1+X|\theta|)/T).\label{eq:arch}
\end{align}
For the first bound the weight including $1/y$ has $B$th
derivative of $L^1$ norm $O_B((T/X)^B)$, by the rapid decay
of $K$ and its derivatives. Integrate by parts. For the
second, substitute $w=T\log(v/y)$ to get
\[
 E_y(\theta)=\int_\R K(w)\Psi(y e^{w/T}/X)e^{w/T}
                  e(-\theta y(e^{w/T}-1))\,\dd w.
\]
On the support $e^{w/T}$ is between two positive constants.
On the oscillatory factor the operator $y\partial_y$ equals
$T(1-e^{-w/T})\partial_w$. Integration by parts in $w$ and
$T|1-e^{-w/T}|\ll|w|$ give the uniform derivative bound.
The approximation by one follows from $\int K=1$,
$\Psi(y/X)=1$ and the mean value theorem.

Expand $\mathfrak c_j$ and use Poisson summation in $n$. The part of
$\widehat G(\xi)$ for a reduced fraction $h/j$, $j\le R$, is
\begin{equation}\label{eq:poismodel}
    \sum_{\theta\in \xi-h/j+\Z}
           \sum_y C(y)e(-y\xi)E_y(\theta).
\end{equation}
At most one fraction and lift have $|\theta|\le R^3/X$
by separation. The total of the others is
$\ll_B X^{1+o(1)} R^{2-B}$ by \eqref{eq:arch} for $B>1$.
If there is a lift with $|\theta|\le2R/X$, its term
reproduces $\widehat C(\xi)$ within $O(X^{1+o(1)}/R)$.
Otherwise take a reduced approximation $h/d$ to $\xi$ by
Dirichlet's theorem with $d\le\lfloor X/R\rfloor$ and error
at most $1/(d\lfloor X/R\rfloor)$. Then $d>R$.
For any $Z'$ a Cauchy inequality in $v$ gives
\begin{align*}
 \abs{\sum_{y\le Z'} C(y)e(-y\xi)}^2
  &\les X\left(V+\sum_{1\le h'\le2U}
                      \min\{V,\norm{h'\xi}_{\T}^{-1}\}\right)\\
  &\les X^2(U^{-1}+V^{-1}+d^{-1}+d/X).
\end{align*}
Here $\norm{\cdot}_{\T}$ is distance to the nearest integer.
The conditions $uv,u'v\le Z'$ intersect the dyad in an
interval in $v$. The points $h'\xi$ on any interval of
length $d/2$ are separated by at least $1/(2d)$ modulo one,
giving $O(V+d\log(2d))$ on that interval. This bounds
$\widehat C$ and, by partial summation using \eqref{eq:arch},
the possible remaining lift in \eqref{eq:poismodel}.
This proves the Fourier estimate.

\subsect{The multiplicative expansion}
We claim that for $n>0$
\begin{equation}\label{eq:mellin}
 G(n)=\Psi(n/X)\sum_{\substack{l\le R\\l\mid n}}
      \sum_{d\le R/l}\sum_{\chi\bmod d}^{*}
      \int_{-T}^T B_{l,\chi}(t)\chi(n/l)e(t\log n)\,\dd t
\end{equation}
for coefficients satisfying
\begin{equation}\label{eq:mass}
 \sup_{l\le R}\ \sum_{d\le R/l}\sum_{\chi\bmod d}^{*}
          \int_{-T}^T |B_{l,\chi}(t)|\,\dd t\le X^{o(1)}.
\end{equation}
The star here denotes primitive characters, including the
character of conductor one. This proves the pointwise bound
in \eqref{eq:basicmodel} by the divisor bound. The same holds
after any measurable restriction on the parameters in
\eqref{eq:mellin}.

For $j=dr$ and a primitive $\chi\bmod d$, put
$F_{j,\chi}(n)=\sum_{h\bmod j}^{*}\chi(h)e_j(hn)$.
Character orthogonality on the units of $j$ gives
\[
 \mathfrak c_j(n-y)=\frac{1}{\ph(j)}
     \sum_{dr=j}\sum_{\chi\bmod d}^{*}
                   F_{j,\chi}(n)\ov{F_{j,\chi}(y)}.
\]
Möbius inversion of $(h,r)=1$ and the Gauss sum give
\begin{equation}\label{eq:gauss}
 F_{dr,\chi}(n)=\tau(\chi)\!\!
      \sum_{\substack{l\mid r\\l\mid n}}
          l\mu(r/l)\chi(r/l)\ov{\chi(n/l)}.
\end{equation}
Indeed after writing $h=(r/l)h'$ the sum over $h'\bmod dl$
vanishes unless $l\mid n$, when it equals
$l\tau(\chi)\ov{\chi(n/l)}$. Here $|\tau(\chi)|^2=d$,
also for $d=1$. The argument allows $(d,r)>1$.

Use \eqref{eq:gauss} on both sides and insert
$K_T(\log(n/y))=\int_{-T}^T W_0(t/T)e(t\log n-t\log y)\,\dd t$.
Reindex by conjugation on the $n$ side. To prove
\eqref{eq:mass} it suffices to bound, for fixed $l$,
\begin{equation}\label{eq:masssum}
 \sum_{\substack{r\le R\\l\mid r}}
 \sum_{d\le R/r}\frac{dl}{\ph(dr)}
 \sum_{e\mid r}e\sum_{\chi\bmod d}^{*}\int_{-T}^T
   \abs{\sum_{e\mid y}\frac{C(y)}y \chi(y/e)e(-t\log y)}\,\dd t .
\end{equation}

\subsect{Two applications of the hybrid large sieve}
For $TR^2\ll L\le 4X$ and $|a_n|\le X^{o(1)}$,
\begin{equation}\label{eq:hybrid}
 \sum_{d\le R}\sum_{\chi\bmod d}^{*}\int_{-T}^T
 \abs{\sum_{n\sim L}\frac{a_n}{n}\chi(n)e(-t\log n)}^2
                   \dd t \le X^{o(1)} .
\end{equation}
To see this, take a moving interval of length $1/(3T)$
in $\log n$. Its Fourier transform has modulus $\gg 1/T$
on $[-T,T]$. By Plancherel it suffices to integrate the
squared character sums in the moving interval over its
position and multiply by $O(T^2)$. The multiplicative large
sieve \cite[Theorem~7.13]{IK} there costs $O(R^2+L/T)$
times the sum of squared coefficients. Each $n$ enters for
a length $1/(3T)$, proving \eqref{eq:hybrid}.

In the innermost sum of \eqref{eq:masssum} write $y=uv$,
$e_1=(u,e)$ and $e_2=e/e_1$. Then $u=e_1u'$, $v=e_2v'$
and $(u',e_2)=1$. This encodes $e\mid uv$ exactly and
$\chi(y/e)=\chi(u')\chi(v')$. Both new lengths are at least
$X^\gamma/R\gg TR^2$. Incorporate $(u',e_2)=1$ into the
first coefficient. By Cauchy's inequality in $d,\chi,t$
and \eqref{eq:hybrid}, the sum of integrals of the absolute
value over all $d\le R/r$ and primitive characters is
$\le X^{o(1)}/e$, including the $\tau(e)$ choices and the
factor $1/e$ in $1/y$. Since $d/\ph(dr)\les1/r$,
\eqref{eq:masssum} is
$\les\sum_{r\le R,\ l\mid r}l/r\les1$. This proves
\eqref{eq:mass}.

\section{Large conductors or large Mellin frequencies}\label{sec:cubes}

It will be useful to split the model at different heights
at successive steps of a Gowers norm induction. We first
give a uniform estimate for the discarded part.

\begin{lem}\label{lem:high}
Let $2\le j\le s$ and $1\le Z\le T$. Under
\eqref{eq:modelrange} and \eqref{eq:mass}, restrict
\eqref{eq:mellin} to any measurable subset of the parameters
with $\max(d,|t|)\ge Z$. The resulting function $G_{\rm high}$
satisfies
\begin{equation}\label{eq:high}
       \norm{G_{\rm high}}_{\Gowers^j(\F_{P_0})}
           \ll X^{o(1)} Z^{-\delta_j}
\end{equation}
with $\delta_j=1/(48D(D-1)^2(j+1))$, $D=2^j$.
\end{lem}

\subsect{Two elementary cube bounds}
Write $L_\omega=x+\omega\cdot h$ and
$b_j=1/(6D(D-1))$. For any primitive character
$\chi\bmod d$ we have
\begin{equation}\label{eq:local}
              \norm{\chi}_{\Gowers^j(\Z/d\Z)}\ll_j d^{-b_j+o(1)} .
\end{equation}
See \cite[Appendix B]{Pei} for sharper estimates. We include
a proof of the required saving. By the Chinese remainder
theorem it suffices to treat $d=p^e$ with a constant depending
only on $j$ at each prime. When $e=1$, outside a proportion
$O_j(1/p)$ of the $h$ the translations $\omega\cdot h$ are
distinct. The rational function
$\prod_\omega L_\omega^{(-1)^{|\omega|}}$ then has a simple
zero. Replace each denominator factor by its power of exponent
$\operatorname{ord}(\chi)-1$. The resulting polynomial has
a simple root and at most $D$ distinct roots, so the Weil bound
\cite[Theorem~5.41]{LN} gives
$O_j(p^{-1/2})$ for the average over $x$.

For $e\ge2$ put $k=\lfloor e/2\rfloor$. On the subgroup
$1+p^{e-k}y$, $\chi$ equals $e_{p^k}(u y)$ with $p\nmid u$,
since the composition law on $y$ is additive and primitivity
requires nontriviality on $1+p^{e-1}\Z$. This also works for
$p=2$. Restrict to unit values of all $L_\omega$. Averaging
the shift $x\mapsto x+p^{e-k}z$ forces
\[
 P_h(x)=\sum_\omega(-1)^{|\omega|}
               \prod_{\nu\ne\omega} L_\nu \equiv 0\bmod p^k.
\]
The coefficient of $x^{D-1-j}$ is $j!\prod_i h_i$.
Indeed in the expansion of $\sum_\omega(-1)^{|\omega|}/L_\omega$
at infinity all moments below order $j$ vanish by finite
differencing. At order $j$ the only surviving monomial uses all
the $h_i$. This is an integral identity even after specialization
to repeated translates.

Except for a proportion $O_j(p^{-e/(6j)})$ of the $h$,
the valuation of this coefficient is less than $e/6$,
by counting large valuations of any one $h_i$ and using
$p^{v_p(j!)}\le j!$. For such $h$ remove the content at
$p$, of valuation $v<e/6$. The resulting polynomial is primitive
at $p$ of degree at most $D-1$. Its roots modulo $p^{k-v}$
occupy at most $D-1$ classes modulo
$p^w$, $w=\lceil(k-v)/(D-1)\rceil$. Otherwise interpolate
on $D$ roots distinct modulo $p^w$. Each Lagrange denominator
has valuation $\le(D-1)(w-1)<k-v$, making every coefficient
divisible by $p$. This contradiction bounds the density by
$(D-1)p^{-w}$. Now $k-v\ge e/6$, and taking the $D$th root
proves \eqref{eq:local}, since $O_j(1)$ per prime costs $d^{o(1)}$.

For $g=(b',d)$ we also have
\begin{equation}\label{eq:step}
 \norm{\chi(v+b'\,\cdot)}_{\Gowers^j(\Z/d\Z)}
     \le g^{(j+1)/D}\norm{\chi}_{\Gowers^j(\Z/d\Z)} .
\end{equation}
Its $D$th power is the cube average conditional on $x\equiv v\bmod g$
and $g\mid h_i$ for all $i$. The numerator is the cube of
$\chi\,\ind_{v\bmod g}$, bounded by the unrestricted norm
to the $D$th power since the indicator has Fourier $\ell^1$
norm one. The conditioning probability is $g^{-j-1}$.
These norms are unchanged upon lifting to a multiple of the
period.

For the real place put $f_t(v)=\Psi(v)e(t\log v)$ on $v>0$,
extended by zero. Use the integral in \eqref{eq:gowers} with
Lebesgue measure to define the norm on $\R$. We have
\begin{equation}\label{eq:real}
             \norm{f_t}_{\Gowers^j(\R)}
                       \ll_j (1+|t|)^{-b'_j}
\end{equation}
with $b'_j=1/(2jD)$. For $|t|\ge2$ discard the region
$\min_i|h_i|\le |t|^{-1/(2j)}$, of volume $O_j(|t|^{-1/(2j)})$
on the support. On the interval in $x$ where every $L_\omega$
is in $[1/2,5]$, the derivative of the phase without $t$ is
\[
 \sum_\omega\frac{(-1)^{|\omega|}}{x+\omega\cdot h}
       =j!\left(\prod_i h_i\right)
             \int_{[0,1]^j}(x+u\cdot h)^{-j-1}\,\dd u.
\]
It is monotone and has modulus $\gg_j\prod_i|h_i|$. The first
derivative test with a weight of bounded variation gives
$O_j(|t|^{-1/2})$ on the retained region before taking the
$D$th root.
\subsect{Keeping the density of the divisibilities}
Expand the $D$th power on the left of \eqref{eq:high},
fixing the parameters at each vertex. There is no wrap-around
in a contributing cube. In fact $x$ and each difference between
adjacent vertices have representatives in $[-5X,5X]$,
and all the resulting forms have modulus $<P_0/2$.
The integer factors have a common period
$P=\prod_\omega l_\omega d_\omega\le R^D$. Write
\[
  F_\omega(y)=\ind_{l_\omega\mid y}\chi_\omega(y/l_\omega),
  \quad C_*=\E_{x,h\bmod P}\prod_\omega
                   \cc^{|\omega|}F_\omega(L_\omega),\quad
  \rho(\mathbf l)=\E_{x,h\bmod P}\prod_\omega\ind_{l_\omega\mid L_\omega}.
\]
Define $F_\omega$ to be zero off the indicated multiples.
Then $|C_*|\le\rho(\mathbf l)$, and $\rho$ is independent of
the conductors. Separating residues modulo $P$ and taking
Riemann sums gives, up to a constant phase and before
multiplication by the coefficients,
\begin{equation}\label{eq:cubeseparate}
  (X/P_0)^{j+1} C_*
  \int_{\R^{j+1}}\prod_\omega\cc^{|\omega|}f_{t_\omega}(L_\omega)
                      \,\dd x\,\dd h
            + O_j(P(1+T)/X).
\end{equation}
The real support lies in a fixed box and the first derivatives
are $O_j(1+T)$. The total error after \eqref{eq:mass} is
$\les X^{-1} R^{2D}(1+T)$, acceptable by \eqref{eq:modelrange}.

For estimates of $\rho$ take a common period divisible by
all integers up to $R$. Write $\tau_R(y)=\sum_{l\le R}\ind_{l\mid y}$.
For every fixed integer $k\ge1$,
\[
 \E_y \tau_R(y)^k
  \le \prod_{p\le R}\left(1+\sum_{v\ge1}(v+1)^k p^{-v}\right)
  \ll_k(\log(2R))^{O_k(1)},
\]
where the product is over primes. This follows by expanding
in reciprocals of least common multiples.
By Hölder's inequality $\sum_{\mathbf l}\rho(\mathbf l)\les1$.
If $|t_0|\ge Z$, use \eqref{eq:real} on the origin and
Gowers--Cauchy--Schwarz on the real integral, in which
the other functions have bounded norms. Together with
\eqref{eq:mass} this gives the saving.

Otherwise $d_0\ge Z$. Fix a residue class of $(x,h)$ modulo
$P_*=\prod_\omega l_\omega$ satisfying all divisibilities,
and write $(x,h)=(x_0,h_0)+P_*(z,k)$. The conditional
average is a mixed cube on $\Z/(P/P_*)\Z$. The factor at
the origin is
\[
                 \chi_0(x_0/l_0+b'z),\qquad
                  b'=\prod_{\omega\ne0} l_\omega.
\]
Every other factor is a $1$-bounded function of $z+\omega\cdot k$.
By Gowers--Cauchy--Schwarz, \eqref{eq:local} and \eqref{eq:step},
\[
 |C_*|\ll_j \rho(\mathbf l)\,(d_0,b')^{(j+1)/D}d_0^{-b_j+o(1)} .
\]
Choose $\zeta=1/(24(D-1)(j+1))$, so that
$\zeta(j+1)/D=b_j/4$.
For $(d_0,b')\le Z^\zeta$ we can sum this estimate directly.

\subsect{When the common divisor is large}
Keep $l_0,d_0,\chi_0,t_0$ fixed. If $(d_0,b')>Z^\zeta$,
then $(d_0,l_\omega)>Z^{\zeta/(D-1)}=:Z_1$ for some
$\omega\ne0$. Some divisor of $d_0$ exceeding $Z_1$ must
divide $L_\omega$. Conditional on $l_0\mid x$, each such
$L_\omega$ is uniform because one increment has coefficient
one. The probability of the union of these events is at most
$(D-1)\tau(d_0)/Z_1$. Under the same conditioning the product
$\prod_{\omega\ne0}\tau_R(L_\omega)$ has second moment
$\le X^{o(1)}$ by Hölder. Cauchy's inequality therefore gives
\[
  \sum_{\substack{(l_\omega)_{\omega\ne0}\\(d_0,b')>Z^\zeta}}
       \rho(\mathbf l)\les l_0^{-1}Z_1^{-1/2}.
\]
This bound is uniform in the fixed conductor. Use
\eqref{eq:mass} at the other vertices first, then at the
origin, and finally sum $1/l_0$. The three savings in the
$D$th power have exponents
\[
 b'_j,\qquad 3b_j/4,\qquad \frac{\zeta}{2(D-1)}=D\delta_j
\]
in $Z$. The last is the smallest, and the error in
\eqref{eq:cubeseparate} is admissible even for $Z=T$.
This proves Lemma~\ref{lem:high}.
The absence of $l_0$ from the product defining $b'$ is
essential to the conditional argument.

\section{Uniformity of the remainder}\label{sec:uniformity}

We prove \eqref{eq:modelU}. Work on $\mathcal H=\F_{P_0}$,
with normalized Fourier transform
$\widehat f_{\mathcal H}(\xi)=\E_x f(x)e_{P_0}(-\xi x)$.
We need the following quantitative version of the bilinear
theorem of Pei \cite[Theorem~1.2]{Pei}. The proof in
Appendices~\ref{sec:boxes}--\ref{sec:products} uses the three
shifts of \cite{Shears}. A grouping of the faces of a cube
allows a slightly smaller second term in \eqref{eq:cost}.
The letters $s,M,N$ in the next statement are local to it.

For $j\ge1$ put $\ell=2^j$ and define
\begin{equation}\label{eq:cost}
 b(\ell)=7\cdot3^{\ell-1}+8\ell^5,\qquad
 A_j=2^{b(2^j)}.
\end{equation}
The first term counts the losses in a recursion with three
copies. The second allows for rational approximation on cubes.

\begin{thm}\label{th:bil}
Fix $s\ge3$, $c>0$ and $0<\gamma\le 1/2$. Let
\begin{equation}\label{eq:eps}
 \eps_0=\tfrac18\min(c,\gamma),\qquad
 \eps_j=\eps_0/(A_1\cdots A_j),\qquad \eps=\eps_{s-2}.
\end{equation}
Suppose $X\ge2$, $p$ is prime and
\begin{equation}\label{eq:range}
 X^\gamma\le M\le N,\qquad X^{1-\eps}\le MN\le X,\qquad
 X^{1-\eps}\le p\le X^{1+\eps}.
\end{equation}
Let $c_1,\ldots,c_s$ be distinct elements of $\F_p$ and
$f_i:\F_p\to\mathbb C$ be $1$-bounded. If
$\min_i\norm{f_i}_{\Gowers^{s-1}(\F_p)}\le X^{-c}$, then for any
$1$-bounded sequences $\alpha,\beta$,
\begin{equation}\label{eq:bil}
 \abs{\frac1{MN}\sum_{m\sim M}\sum_{n\sim N}
    \alpha_m\beta_n\E_{x\in\F_p}\prod_{i=1}^s f_i(x+c_i mn)}
       \ll_{s,c,\gamma} X^{-\eps/2^s}.
\end{equation}
\end{thm}

For Proposition~\ref{prop:model} define
\begin{equation}\label{eq:modelcost}
 c_2=b_0/5,\qquad
 c_j=\frac{c_{j-1}}{2^{2j+5}\prod_{i=1}^{j-2}A_i}
                 \qquad(3\le j\le s).
\end{equation}
This is the calculation of \cite[\S8]{Shears} with the costs
of \eqref{eq:cost}. We track both insertions of a function at
the origin because the subtracted model has a different
expansion from the convolution.

\subsect{Two insertions in a cube}
Write $F=C-G$, and on $\mathcal H$ put
\[
 \cU_j(B;F)=\E_{x,h} B(x)
      \prod_{0\ne\omega\in\{0,1\}^j}
               \cc^{|\omega|}F(x+\omega\cdot h).
\]
By \eqref{eq:basicmodel} and the divisor bound,
$\norm F_\infty\le X^{o(1)}$. Parseval gives
\[
 \norm{F}_{\Gowers^2}^4
   =\sum_\xi|\widehat F_{\mathcal H}(\xi)|^4
   \le\norm{\widehat F_{\mathcal H}}_\infty^2\E|F|^2
   \les R^{-1}.
\]
Thus the assertion holds for order two. Suppose
$3\le j\le s$ and $\norm{F}_{\Gowers^{j-1}}\ll X^{-c_{j-1}}$.
Set $c=c_{j-1}/2<\gamma$.
In $\cU_j(C;F)$ set $x=uv$, $y=x+h_1$, $w_i=h_i-h_1$,
so $w_1=0$. Given $w$, a vertex of weight $k>0$ has argument
\[
     k\left(y+\frac{1-k}{k}uv\right)+\omega\cdot w .
\]
Group the factors by $k$, as in \cite[Lemma~5.10]{Pei}.
There are $j$ distinct slopes. The factor at $k=j$ is a
single translate and dilate of $F$ or its conjugate, hence
has $\Gowers^{j-1}$ norm at most $X^{-c}$. Normalize all
weights and functions by majorants $X^{o(1)}\ge1$.
The change of averages costs $UV/P_0$. Apply
Theorem~\ref{th:bil} with $j$ slopes, the shorter
of $U,V$ first, and $p=P_0$. The constant multiples
of $X$ in the prime range satisfy \eqref{eq:range} for
large $X$. This gives
\[
           |\cU_j(C;F)|\les X^{-c_{j-1}/(2^{j+4}
                                     \prod_{i=1}^{j-2} A_i)}.
\]

For the other insertion choose $Z=X^\epsilon$ with
$\epsilon=c_{j-1}/4<b_0$.
Write $G=B+G_{\rm high}$, keeping $\max(d,|t|)<Z$ in $B$.
By Lemma~\ref{lem:high} and Gowers--Cauchy--Schwarz,
\[
 |\cU_j(G_{\rm high};F)|\le
 \norm{G_{\rm high}}_{\Gowers^j}\norm F_{\Gowers^j}^{2^j-1}
                           \les Z^{-\delta_j}.
\]
We have used just the pointwise bound on $F$ in this step.
\subsect{Small conductors with possibly large divisors}
Let $D=2^j$, $k=D/4$ and
$\Delta_h B(x)=B(x+h)\ov{B(x)}$. For a tuple $h$ the symbol
$\Delta_h$ denotes the iterated difference. We use the
mixed cube estimate of Pei \cite[Lemma~5.7]{Pei},
\begin{equation}\label{eq:mixed}
 |\cU_j(B;F)|\le \mathcal M^{2/D}
               \norm F_{\Gowers^{j-1}}\norm F_{\Gowers^j}^{D-2},
 \quad
 \mathcal M=\sum_{\xi\in\mathcal H}
   \max_{h\in\mathcal H^{j-2}}
       |(\Delta_h B)^{\wedge}_{\mathcal H}(\xi)|^2 .
\end{equation}
For clarity, Cauchy's inequality on the two opposite faces
of the cube gives
\[
 |\cU_j(B;F)|^2\le
 \norm F_{\Gowers^j}^D\E_y|\cU_{j-1}(\Delta_y B;\Delta_y F)|.
\]
For $j=3$, bound the last average by Fourier inversion by
$\E_y\sum_\xi a(\xi)|(\Delta_y F)^\wedge_{\mathcal H}(\xi)|^3$,
with $a$ the maximum modulus in \eqref{eq:mixed}.
Cauchy's inequality and Parseval in $y$ give the bound
$\mathcal M^{1/2}\norm F_{\Gowers^2}^2\norm F_{\Gowers^3}^4$,
since
\[
  \E_y |(\Delta_y F)^\wedge_{\mathcal H}(\xi)|^2
   =\sum_\alpha|\widehat F_{\mathcal H}(\alpha)|^2
         |\widehat F_{\mathcal H}(\alpha-\xi)|^2
   \le\norm F_{\Gowers^2}^4 .
\]
For $j\ge4$ use the induction estimate with the same envelope
$a$ and Hölder exponents $D/4,D/(D-4)$ in $y$, using
$\E_y\norm{\Delta_y F}_{\Gowers^i}^{2^i}
=\norm F_{\Gowers^{i+1}}^{2^{i+1}}$. This proves \eqref{eq:mixed}.

We claim
\begin{equation}\label{eq:menv}
                    \mathcal M\les Z^{2k+2}.
\end{equation}
The argument adapts \cite[Lemma~5.9]{Pei}. The $k$ factors
have shifts $r_\omega$, the centred representatives of
$\omega\cdot h$, and $r_0=0$. In a nonzero product
$x$ belongs to the intersection of the intervals
$[X/2-r_\omega,5X-r_\omega]$. The factor at $0$ forces
$X/2\le x\le5X$ and any difference of two support points
is already centred, so no additional interval from wrapping
is possible.

In each factor expand
$\ind_{l\mid x+r}\chi((x+r)/l)$ on at most $d\le Z$
classes modulo $ld$. For fixed parameters the conditions
are incompatible or give one class modulo
$m=\lcm_\omega(l_\omega d_\omega)\le R^k$. The product
of the smooth weights has variation $O_j(1+Z)$ on the
intersection, by differentiation. For fixed $m$ the tuple
of $l_\omega$ has at most $\tau(m)^k$ choices since each
$l_\omega$ divides $m$. After fixing these divisors we can
use \eqref{eq:mass} to sum the absolute values over all
remaining parameters.

Expand the single residue class by additive characters,
then sum by parts. Uniformly in $h$ we obtain
\[
 |(\Delta_h B)^\wedge_{\mathcal H}(\xi)|
 \les Z^{k+1}
 \sum_{m\le R^k}\frac1m\sum_{b'\bmod m}
 \frac1{1+X\norm{\xi/P_0-b'/m}_\T}.
\]
After reducing the fractions the weight of $u/q$ is
$O((\log X)/q)$. The fractions are separated by at least
$R^{-2k}\ge1/X$. For the displayed kernel the sum over
fractions at each $\xi$, and the sum over $\xi$ at each
fraction, are both $O_s(\log X)$. By weighted Cauchy the
squared sum in $\xi$ without the prefactor is
$\ll_s(\log X)^4\sum_{q\le R^k}\ph(q)/q^2$. This proves
\eqref{eq:menv}.

Use the full induction bound in \eqref{eq:mixed}. This gives
\[
 |\cU_j(B;F)|\les X^{-c_{j-1}} Z^{1+4/D}
                        \le X^{-c_{j-1}/2}.
\]
In the identity
\[
 \norm F_{\Gowers^j}^D=
  \cU_j(C;F)-\cU_j(B;F)-\cU_j(G_{\rm high};F)
\]
the weakest of the three bounds is the convolution bound.
Indeed
\[
  2^{j+2}\prod_{i=1}^{j-2} A_i\ge
             2^{j+2+14(j-2)}\ge 48D(D-1)^2(j+1)=1/\delta_j .
\]
The second inequality holds at $j=3$ and the right side
increases by a factor less than $32$ at each step.
Taking the $D$th root and absorbing the $X^{o(1)}$ loss
gives \eqref{eq:modelcost}. The model $G$ is unchanged when
we choose a new splitting point $Z$ at the next step.
This proves Proposition~\ref{prop:model}.

\section{Returning to residue classes}\label{sec:periodic}

We prove Theorem~\ref{th:central}, first for one numerator.
Take
\[
 b_0=\min\{10^{-7},\gamma/20\},\qquad R=M^{b_0},\qquad
 T=R^2,\qquad W=M^{b_0/10}.
\]
Here $b_0$ satisfies \eqref{eq:modelrange} for $s=7$.
This fixes the exponent $c_7$ in Proposition~\ref{prop:model}.
Use the parameters
\begin{align}
  \lambda&=2^{-28}c_7,\qquad
  \nu'=2^{-19}\lambda,\quad
  \kappa'=2^{-11}\lambda,\quad
  \sigma'=2^{-13}\lambda ,\label{eq:primeconstants}\\
  \nu&=2^{-21}\lambda=2^{-49}c_7,\qquad
  \kappa=\nu,\quad \sigma=2\nu,\quad\omega=b_0/10 .
                                                    \label{eq:primeconstants2}
\end{align}
These are the relative scales used by Li \cite[\S9]{LiFixed}.
In particular $\nu'=4\nu$, $\sigma'=256\nu$.

First allow $Y$ independent of $MN$ and take
\begin{equation}\label{eq:room}
 Y^{1-\nu'}\le M,N,Q\le Y^{1+\nu'},\qquad
 1\le |a|\le Y^{\kappa'},
\end{equation}
where $\nu',\kappa'<b_0/100$ since $c_7\le b_0/5$. We seek a bound
$O_\gamma(Y^{2-\sigma'})$ for the sum in \eqref{eq:central}
over $q\sim Q$, $(q,a)=1$, in the single class $a\bmod q$
and with only a common interval $uv\in I\subset(M,4M]$.
All coefficient sequences here are fixed across the moduli.
Take $C=\alpha*\beta$ and use the decomposition
$C=F+G$ from Proposition~\ref{prop:model} with $X=M$ and $s=7$.
Restrict both terms to $I$, splitting into the two dyads of
$m$ where necessary.

\subsect{The uniform part}
By Proposition~\ref{prop:raw} the sum of absolute values of
the raw counts with $F$ saves a power. Indeed
$\norm{F}_{\Gowers^7}\ll M^{-c_7}\log M$, so use $c=c_7/2$
after normalizing by an upper bound $Y^{o(1)}\ge1$ for
$\norm F_\infty$. The prime $P_0$ in Proposition~\ref{prop:model}
works for both dyads with $C_0=20000$. For this $c$, the
parameter $\lambda$ of \eqref{eq:rawcost} equals that of
\eqref{eq:primeconstants}. In particular $\nu_0=4\nu'$,
$\kappa_0=2\kappa'$ and $\sigma_0=2\sigma'$. This also
absorbs constant factors at the dyadic endpoints and the
normalization loss.

For a character modulo $q$ of conductor $d\le W$, write it
as the inducing primitive character times the coprimality
condition to $q$. Expand the latter by Möbius inversion
and the primitive character on at most $d$ classes. Each
intersection is empty or a single class. Its indicator has
an expansion in additive phases of total mass at most one.
Consequently \eqref{eq:basicmodel} gives
\[
             \abs{\sum_m F(m)\chi(m)}\les M d R^{-1/2}.
\]
There are at most $W\tau(q)$ characters in the projection.
Summing on $q$ with weight $1/\ph(q)$ and trivially on $n$
gives a cost $\les MN W^2 R^{-1/2}\le Y^{2+2\nu'-b_0/4}$
by \eqref{eq:room}.

\subsect{Intermediate conductors}
For sequences $f,g$ on intervals of scales $M,N$ with
$\norm f_2\ll M^{1/2}(\log Y)^{B_0}$,
$\norm g_2\ll N^{1/2}(\log Y)^{B_0}$, the cost of the
projection to conductors $D<d\le2D$, after taking absolute
values for each character, is
\begin{equation}\label{eq:ls}
 \ll (\log Y)^{O_{B_0}(1)}
       \left(\frac{MN}D+\sqrt{MN}D+M\sqrt N+N\sqrt M\right).
\end{equation}
Here and below intervals of scales $M,N$ may be taken in
$[1,4M]$ and $[1,4N]$. Write $q=dj$ and insert coprimality
to $j$ in both sums. For fixed $j$, Cauchy's inequality
and the multiplicative large sieve on primitive characters
give an upper bound
\[
 \ll \frac{\log Y}{Dj}
          \sqrt{(M+D^2)(N+D^2)}\norm f_2\norm g_2.
\]
We used $1/\ph(dj)\ll(\log Y)/(Dj)$. Summing on $j$ proves
\eqref{eq:ls}. The argument permits taking any part of the
conductor interval. With pointwise bounds $Y^{o(1)}$ we
may use $Y^{o(1)}$ in place of the logarithmic factor.
It follows from \eqref{eq:room} that we can replace
$P_{q,W}$ by $P_{q,R}$ on $G$ at cost
$\les Y^{2+2\nu'-b_0/11}$. Indeed $D\gg W\ge Y^{b_0/11}$
and $D\le R\le Y^{2b_0}$. We have $2\nu'+\sigma'<b_0/11$.

\subsect{A single rational phase}
By \eqref{eq:model}, $G$ is a linear combination of
$e_d(hm)$ times smooth weights, with $d\le R$ and $(h,d)=1$.
For each $y$ in that formula the weight
$\Psi(m/M)K_T(\log(m/y))$ has supremum and total variation
$O(T)$, by the change of variable $w=T\log(m/y)$.
There are $O(R^2)$ rational phases and
$\sum_y |C(y)|/y\les1$. Thus partial summation costs
$\les R^2 T$ to reduce to a single phase on a common
interval $J\subset I$.

Fix $n,q$ with $(n,q)=1$, since otherwise both expressions
vanish. The means in $m$ over a common period of
$e_d(hm)\ind_{mn\equiv a\bmod q}$ and $e_d(hm)P_{q,R}(mn;a)$
both equal
\begin{equation}\label{eq:zeromode}
              \frac1q\ind_{d\mid q}\,e_d(ha\ov n).
\end{equation}
The phase on the right is used only when $d\mid q$.
If $d\nmid q$ the lifts of each class modulo $q$ cancel.
Otherwise $e_d(hm)$ on the units modulo $q$ expands in
characters induced from $d$, all of conductor at most $R$.
Orthogonality gives \eqref{eq:zeromode}. In the projected
sum over $J$, replacing the sum by the number of integers in
$J$ times the mean costs $O(R^3\tau(q)^2/\ph(q))$ for each
$n,q$. Indeed expand coprimality to $q$ as above. On the
multiples of each divisor the primitive twist times the
phase has period at most $R^2$ in the new variable.
\subsect{Nonzero frequencies of the count}
Write $q=zq'$ with $z$ the full part of $q$ supported on
the primes of $d$. There are $\les QY^{-0.001}$ moduli
with $z>Y^{0.001}$. Indeed for fixed $\epsilon>0$ the sum of
$z^{-\epsilon}$ over all integers supported on these primes is
$\prod_{p\mid d}(1-p^{-\epsilon})^{-1}\le Y^{o(1)}$.
Use $z^{-1}\le Y^{-0.001(1-\epsilon)}z^{-\epsilon}$
and take $\epsilon$ arbitrarily small. The count and mean
cost $O(N(1+M/Q))$ per such modulus.

For the other moduli, open the progression by additive
orthogonality. After removing \eqref{eq:zeromode} we have
\[
  \sum_{\substack{j\bmod q\\ \ell=dj-hq\ne0}}
    e_q(aj\ov n)\ \frac1q\sum_{m\in J} e(-\ell m/(dq)),
\]
choosing the lift of $j$ so $-dq/2<\ell\le dq/2$.
The inner weight is $O(d/|\ell|)$. Dualize the absolute
values on $q$ with arbitrary $1$-bounded coefficients.
Fix $z,\ell$ and a reduced class of $n\bmod z$.
The factor of the phase modulo $z$ now depends only on
$q$, as do the conditions on $j=(\ell+hq)/d$. The remaining
phase is
\[
                 e_{q'}(a\ell\,\ov{zdn})
\]
since $q'$ is coprime to $zd$. Apply \cite[Theorem~1]{BC}
to the lengths $zdN,Q/z$ with parameter $\vartheta=a\ell$.
Fix the extra variable in their theorem at one, and support
the first sequence on multiples of $zd$.
The lengths are $\le Y^{1.003}$ up to absolute factors and
their product dominates $|a\ell|$. After extraction of
$d/|\ell|$, the product of the two $\ell^2$ norms is at most
$O(Y^{1+\nu'})$. The resulting bound is
\[
 \les Y^{1+\nu'}\big(Y^{1.003(7/10+1/4)}
                          +Y^{1.003(3/4+1/8)}\big).
\]
The choices of $z$ and the class cost $O(Y^{0.002})$
and the sum of $d/|\ell|$ is $O(d\log Y)$.
Together with the discarded moduli and the projection error
this gives $O(Y^{2-1/2000})$ per rational phase, enough for
the factor $R^2 T\le Y^{5b_0}$ since $5b_0+\sigma'<1/2000$.
This proves the claimed single numerator estimate.

\subsect{The short list of classes}
Return to $Y=\sqrt{MN}$. For a single pair $a,c$ in the
definition of $\cR_q(Y^\kappa)$, replace $n$ by $n'=cn$
with coefficient $\xi_{n'/c}$ on multiples of $c$ and zero
elsewhere. For $(q,ac)=1$ we have
\[
  \ind_{mn\equiv a\ov c\bmod q}=\ind_{mn'\equiv a\bmod q},
   \qquad P_{q,W}(mn;a\ov c)=P_{q,W}(mn';a).
\]
Use the preceding estimate at length $cN$ with $Y$ unchanged.
Indeed $\nu+\kappa<\nu'$ and $\kappa<\kappa'$.
For $Y^{1-3\nu}\le Q\le Y^{1+\nu}$ the hypotheses
\eqref{eq:room} hold. Summing the resulting absolute
bounds over $O(Y^{2\kappa})$ pairs costs at most
$O(Y^{2-\sigma'+2\kappa})$. The saving is greater than
$3\nu$.

For $q\le Y^{1-3\nu}$, orthogonality leaves just conductors
$d>W$. Apply \eqref{eq:ls} on dyads for $d$ and $q$.
It is uniform in the reduced class since we take absolute
values separately for each character. With $D\le Y^{1-3\nu}$,
$D\gg W$ and $MN=Y^2$, all terms in \eqref{eq:ls}
are $\les Y^{2-3\nu}$. This proves the bound up to
$Y^{1+\nu}$ at cost $\les Y^{2-3\nu}$ with no extra cuts.

\subsect{Moving the cuts inside the maximum}
Fix $(i,j,k)\in\mathcal E$. The distinct values of
$u^iv^jn^k$ on our dyads are positive rationals of height
at most $Y^{C}$, with $C$ depending only on the triple.
Their logarithms are in $[-C\log Y,C\log Y]$ and distinct
ones are separated by at least $Y^{-3C}$. Let $B$ be an
integer of size $Y^{3C+2}$. Replace each logarithm by
\[
            \lfloor B i\log u\rfloor+
            \lfloor B j\log v\rfloor+\lfloor B k\log n\rfloor .
\]
This respects strict ordering between distinct values.
A cut on the original monomial therefore has an exact
description by an interval of the new integers, keeping or
discarding all representatives of each tied value together.

Use a period of size $O(BY)$ containing the full range in
centred representatives. The Fourier coefficients of any
such interval admit the \emph{same} majorant
$O(1/(1+|r|))$ for centred frequencies $r$. Each phase
separates into three factors of modulus one. For the finite
list of monomials multiply these expansions. Even when the
cuts depend on $q$ and the class, the common majorants
can be taken outside the sum over $q$. For each frequency
tuple the three twisted coefficients are fixed across
the moduli. The total cost $(\log Y)^{O_{\mathcal E}(1)}$
leaves a saving of $2\nu$. This
proves Theorem~\ref{th:central}.

\subsect{Proof of Corollary~\ref{cor:sw}}
Theorem~\ref{th:central} still gives a power saving for
the projected discrepancy by normalizing the divisor
bounds. To remove the nonprincipal characters above
$(\log Y)^{B_2}$ and up to $W$, apply the same separation
of the cuts and \eqref{eq:ls} on each conductor dyad.
The $\ell^2$ norms satisfy the required bounds by divisor
moments, also after grouping $u,v$ and twisting. Take
$B_2$ large depending on the desired saving and the fixed
parameters. The term $\sqrt{MN}D$ saves a power since
$D\le W=M^\omega$.

For the remaining nonprincipal characters write $q=dj$,
where $1<d\le(\log Y)^{B_2}$ is the conductor.
Fix the two variables other than the one with
\eqref{eq:sw}. The cuts restrict that variable to an interval
or to the empty set. Sum \eqref{eq:sw}, with $h=j$ there,
against the nonprincipal primitive character modulo $d$.
The mean cancels. All three scales are polynomial in $Y$.
After summing over the other two variables each character
therefore costs $O_C(d\tau(j)^B Y^2(\log Y)^{-C})$
for every fixed $C$, absorbing logarithmic divisor losses.
There are at most $d$ characters for given $d,j$ and
$1/\ph(dj)\ll(\log Y)/(dj)$. Thus the total is
\[
 \ll_C Y^2(\log Y)^{1-C}
        \sum_{d\le(\log Y)^{B_2}}d
        \sum_{j\le Y^{1+\nu}}\tau(j)^B/j ,
\]
which suffices upon increasing $C$. This leaves precisely
the coprime average.

\section{Selecting factors of a prime count}\label{sec:selection}

Here and through Section~\ref{sec:primes}, $a\ne0$ is fixed.
We give the reduction to Theorem~\ref{th:central} in detail.
The argument uses the convolution logarithm and the rough
factors of \cite[Sections~6--9]{Profiles}. We can stop at
the first central partition into two groups of at least two
factors each. This avoids identifying all the central subsets
and removes the need to distinguish the two four-factor
regions in \cite[Proposition~8.1]{Profiles}.

Let $\nu$ be from Theorem~\ref{th:central} at $\gamma=1/5$.
Fix
\[
  \delta=\nu/32<10^{-10},\qquad
  L=\log x,\qquad z=x^{0.16},\qquad
  z_0=\exp(L/(\log L)^3).
\]
Put $H(w)=\ind_{w>1}\ind_{P^-(w)>z}$,
where $P^-$ denotes least prime factor and $P^-(1)=\infty$.
For $x<w\le y\le2x$ write
\[
 D_q(f)=\sum_{x<w\le y} f(w)
       \left(\ind_{w\equiv a\bmod q}
                  -\frac{\ind_{(w,q)=1}}{\ph(q)}\right).
\]
We work with moduli in a dyad
\begin{equation}\label{eq:qrange}
     \tfrac12\sqrt x\, L^{-B_1}\le Q\le x^{1/2+\delta/2},
                  \qquad q\sim Q,\quad (q,a)=1,
\end{equation}
where $B_1$ is fixed. Call a discrepancy negligible if
the sum of its absolute values over these moduli is
$\ll xL^{-A}$ for each fixed $A>0$, uniformly in the
common endpoint $y$. Constants can depend on $A,B_1,a,\delta$.
The lower part of the range for primes will follow directly
from Bombieri--Vinogradov. We can bound the sum on a subset
of a dyad by that on the whole dyad.

\subsect{Rough factors and boundaries}
On $w\le2x$ the convolution logarithm of $\ind_{\{1\}}+H$ is
\begin{equation}\label{eq:primeid}
             \sum_{j=1}^6\frac{(-1)^{j-1}}j H^{*j},
\end{equation}
since $z^7>2x$ for sufficiently large $x$. By the Euler
product, its value is $1/r$ at $p^r$ for $p>z$ prime
and zero otherwise. On our interval it differs from the
prime indicator only on large prime powers of exponent at
least two. Even all multiples of squares $p^2$ with $p>z$
have count $\ll x/z$. They have negligible discrepancy
with any fixed divisor weight, since each $w$ costs at most
\begin{equation}\label{eq:pointcost}
             \tau(|w-a|)+\sum_{q\le x}1/\ph(q)\le x^{o(1)}.
\end{equation}
Here $w\ne a$ for large $x$.

The $j$ factors in \eqref{eq:primeid} are ordered. We impose
a bounded number of inequalities on their monomials, including
the total product and an order by size when desired. Break the
variables into dyads and then intervals of ratio $1+L^{-B}$,
taking $B$ sufficiently large. Boundary boxes contribute
$O(xL^{-B+O(1)})$ tuples in total, since for each boundary
one coordinate with nonzero exponent is confined to a
relative interval of length $O(L^{-B})$ after fixing the others.
Every length scale is at least a fixed power of $x$.
If $T_0$ tuples of product $w\asymp x$ are removed with
divisor-bounded multiplicity, the cost is
\begin{equation}\label{eq:lossbox}
                       \ll \sqrt{xT_0} L^{O(1)}
\end{equation}
by Cauchy's inequality on the tuples in \eqref{eq:pointcost}
and the fixed moments of the divisor function, using Cauchy
again for multiplicities and shifted factors. This proves
negligibility for sufficiently large $B$ at any desired
precision. The remaining boxes number $L^{O_B(1)}$, so we
can ask for greater precision on each of them.

\subsect{Siegel--Walfisz on a group of factors}
On any retained box, grouping a nonempty collection of
coordinates yields a sequence $c(n)$ of bounded multiplicity,
since the integers have only boundedly many prime factors.
On any covering dyad of
scale $N$ we have \eqref{eq:sw} with $B=1$.
Indeed write one
factor as $pv$ with $p=P^-(pv)>z$, so $p\le P^-(v)$.
Fixing $v$ and all other coordinates leaves an interval
of primes. If the remaining product is not coprime to $hd$
then both terms vanish. Otherwise for $d$ up to any fixed
power of $\log N$ apply Siegel--Walfisz for primes
\cite[Corollary~5.29]{IK}, excluding primes dividing $h$
at cost at most $\tau(h)$ per choice. Those remaining
products have bounded multiplicity and size $O(N/z)$,
and their reciprocal sum costs at most a logarithm. All
prime scales are polynomial in $N$. For larger $d$ use
bounded multiplicity and $1/\ph(d)\ll d^{-1/2}$.
This proves \eqref{eq:sw} with a sufficiently high threshold
between the cases.
\subsect{Lowering the sifting limit in a coordinate}
We can replace any selected $H$ factors by $\ind_{P^-\ge z_0}$
on their intervals at negligible discrepancy. Change them
one at a time. In the difference write the changed factor
as $pv$ with
\[
              z_0\le p\le z,\qquad p\le P^-(v),
                       \qquad p\ \text{prime}.
\]
It was on an interval above $z$, so this is exact.
On each dyad $p\sim N$ subdivide $p$ alone with ratio
$1+L^{-B'}$ to separate $p\le P^-(v)$ and membership
of $pv$ in the given interval. At fixed $v$ and other
coordinates the ambiguous endpoints cost $O(N L^{-B'}+1)$
integers, since the restrictions on $p$ give an interval.
The number of possible remaining tuples is
$\ll(x/N)L^{O(1)}$ per dyad. As $N\gg z_0$, the cost is
negligible by \eqref{eq:lossbox} for $B'$ sufficiently large.

Group $v$ and the remaining factors into a single
divisor-bounded sequence on a bounded number of dyads.
The other sequence is the indicator of primes on a subinterval
of $(N,2N]$. It satisfies \eqref{eq:sw} at scale $N$
by the same argument with $\log N$ throughout, also for
$N\gg z_0$ below a fixed power of $x$. Apply Fouvry and
Radziwi\l\l{} \cite[Proposition~8.1(iii), (57)]{FR} to these
two sequences with product of dyadic scales $X'\asymp x$.
For example, their loss parameter can be $10^{-4}$. Indeed
\[
 \exp((\log X')^{10^{-4}})\le N\le (X')^{101/630-10^{-4}},
 \qquad Q\le (X')^{53/105-10^{-4}},
\]
and the residue is fixed. The divisor majorants can be taken
to be fixed higher divisor functions by counting the factorizations.
The replacement follows on summing the boxes.

\subsect{Three estimates away from the centre}
Take logarithms to base $x$ of the factors of a tuple in
a retained box. The corresponding dyadic scales agree up to
bounded factors, which can be absorbed in all the strict
margins below. Write $\theta=\log_x Q$. Group the factors
into three nonempty blocks of scales $K,L',M'$ and exponents
$k,l,m'$. Write $s'=k+l$. We only use the following tests
if $s'>1/2+\delta$. The gap from $\theta$ is then at least
$\delta/2$, up to $O(1/\log x)$, and
$K L'M'\asymp x$. Each test implies negligible discrepancy.
\begin{enumerate}
\item[(i)] If $s'\le0.565$ and $k,l\ge0.16$, take
$k\ge l$ by exchange and use \cite[Lemma~8.6]{MayI}.
We have $L'\le K\le(KL')^{3/4}$, arranging the lengths
in that order, since $l>s'/4$ with room to spare.
Also $s'<4/7$ and $\theta<127/224$ with fixed margins.
\item[(ii)] If $l$ is a single coordinate and
\[
             3k-l+\theta<0.99,\qquad k-l+2\theta<0.99,
\]
lower its sifting limit and apply \cite[Lemma~8.5]{MayI},
from \cite[Theorem~5*]{BFII}. The other two blocks may keep
their original coefficients.
\item[(iii)] If
\[
  k+\theta<0.97,\quad s'+\theta/7<0.68,\quad
                       s'+3l+\theta<1.77 ,
\]
use \cite[Proposition~8.3]{MayI}, since $0.68<153/224$
and $1.77<57/32$.
\end{enumerate}
In (i) and (iii) both blocks are supported on integers with
least prime exceeding $z_0$, and \eqref{eq:sw} holds by
the preceding argument. All three tests admit a sufficiently
small fixed loss in the exponents. For the lower bound on
$Q$ in (iii), take the requested logarithmic saving larger
than $B_1+2$ as well. This works since $B_1$ is fixed in
\eqref{eq:qrange}.

\subsect{One partition suffices}
Order the logarithms to base $x$ of the actual factors as
$t_1\ge\cdots\ge t_j$. Thus $t_j>0.16$ and
$1\le\Sigma=\sum_i t_i\le1+\log_x2$. A partition is
central if both sums lie in $[1/2-\delta,1/2+\delta]$.
If it fails, one side has sum $>1/2+\delta$.

For one or two factors, or for three with $t_1\le0.41$,
we use Lemma~\ref{lem:intervals} below. For three with
$t_1>0.41$, take $k=t_3,l=t_1$. Then $t_3\le0.295+o(1)$ and
$t_1+t_3\ge(\Sigma+t_3)/2\ge0.58$ since $t_2\le t_1$.
Thus (ii) applies.

For four factors use the partition
$(t_1,t_4)\mid(t_2,t_3)$. Since
$t_2+t_3\le 2(\Sigma-t_4)/3\le0.56+o(1)$,
a sum above $0.565$ must be $t_1+t_4$.
In this case $t_4\le(\Sigma-0.565)/2$ and $t_1>0.347$ for
large $x$. Test (ii) applies with $k=t_4,l=t_1$.
If the larger sum is in $(0.5+\delta,0.565]$, use (i).

For five use $(t_1,t_2)\mid(t_3,t_4,t_5)$. The first side
has sum at most $0.52+o(1)$ so (i) applies if this sum
exceeds $1/2+\delta$. If the second sum exceeds this
threshold, take $k=t_3+t_4,l=t_5$. We have
$s'\le0.6+o(1)$, $l\le0.2+o(1)$ and
$k\le0.44+o(1)$, giving (iii).

For six, take $(t_1,t_2,t_3)\mid(t_4,t_5,t_6)$. Each triple
sums to at most $0.52+o(1)$. If necessary apply (i) to the
larger side with two factors grouped against one.
Thus only central partitions into groups of at least two
factors each remain. All comparisons just used are among
the allowed monomial cuts.

\section{The estimates with at most three intervals}\label{sec:intervals}

\begin{lem}\label{lem:intervals}
On each box of Section~\ref{sec:selection}, one or two
factors of $H$ have negligible discrepancy. The same holds
for three if all three scales are $\ll x^{0.41}$.
\end{lem}

\begin{proof}
We use the rank-three correlation method of
\cite[Section~20]{MayI} and the composite-modulus treatment
in \cite[Section~3]{ClaudeI}, as in \cite[Section~7]{Profiles}.
Here simple losses for small bad parts suffice.

Lower all sifting limits as in Section~\ref{sec:selection}.
For $j\le3$ expand the $j$ resulting indicators by
inclusion-exclusion, retaining only divisors $d_i\le x^{10^{-6}}$
made up of primes below $z_0$. With $\vartheta=1/\log z_0$,
the sum of reciprocals of discarded divisors in one coordinate is
\[
  \le \exp(-10^{-6}(\log L)^3)
                   \prod_{p<z_0}(1+p^{\vartheta-1})
       \ll \exp(-10^{-6}(\log L)^3)L^{O(1)} .
\]
This follows from Mertens' estimate. Counting multiples also
for the other divisors costs only powers of $L$, and
\eqref{eq:lossbox} applies with the extra divisor multiplicities.
In the retained terms divide the intervals by the $d_i$
and use the class $b=a\ov{\prod_i d_i}\bmod q$.
If some $d_i$ is not invertible, both counts vanish.

One interval costs $O(1+\tau(q)/\ph(q))$ per modulus,
by counting and Möbius inversion. For two intervals completion
gives $O(q^{1/2+o(1)})$ by the Weil bound for Kloosterman
sums \cite[Corollary~11.12]{IK}. Indeed the terms with a
zero frequency cancel. The nonzero ones are bounded in total by
a constant times
\[
  \sum_{1\le h,k\le q}
     \frac{\tau(q)\sqrt q\,(h,k,q)^{1/2}
                     +(h,q)(k,q)/\ph(q)}{hk}
                  \ll q^{1/2+o(1)}.
\]
Both bounds allow the required summations over divisors and
moduli.

\subsect{Three intervals}
Write $q=fr$ where $f$ is the product of the exact prime
powers of exponent at least two in $q$, so $r$ is squarefree
and $(r,f)=1$. Omit $f>x^{0.001}$ before the sieve expansion.
There are $O(Qx^{-0.0005})$ such moduli, since the reciprocal
sum over powerful integers $f>F$ is $O(F^{-1/2})$ by writing
$f=u^2v^3$. Their cost per modulus is $\les x/Q$ by
the divisor bound for the product of the original intervals.

Let $T_1\le T_2\le T_3$ be the divided scales. We have
$T_3\ll x^{0.41}$ and $T_1T_2\ll x^{2/3}$.
For $h\bmod q$ let $G_i(h)$ be the sum of $e_q(-hn)$
on the divided interval. Set
\[
  F_q(\mathbf h;b)=\sum_{\substack{b_1,b_2,b_3\bmod q\\
                       b_1b_2b_3\equiv b\bmod q}}
               e_q(\mathbf h\cdot\mathbf b),\qquad
  \Kl_3(t;m)=m^{-1} F_m((1,1,1);t).
\]
Fourier inversion gives the discrepancy as
\begin{equation}\label{eq:kl3}
 q^{-3}\sum_{\mathbf h\bmod q}\prod_i G_i(h_i)
            \left(F_q(\mathbf h;b)-\frac{\prod_i \mathfrak c_q(h_i)}{\ph(q)}\right).
\end{equation}
The bracket vanishes if some $h_i=0$. Otherwise the Ramanujan
term costs $\les q^{-1}$ using $|\mathfrak c_q(h)|\le(h,q)$ and
$|G_i(h)|\ll q/|h|$ on centred representatives.
Fix signs and dyads $|h_i|\sim H_i$, allowing $H_i=1/2$.
Put $B_i=\min(T_i,q/H_i)$, $\zeta_i=H_iB_i/q$.
Then $|G_i(h_i)|\ll B_i$ and $\zeta_i\le1$.

For each prime of $r$ prescribe which $h_i$ vanish modulo
that prime. There are $\les1$ patterns. Let $D$ be the
product of the primes with at least one vanishing index,
$d_i'$ the product for index $i$, and $g$ the product
for all three indices simultaneously. At $p\mid D$ the local
factor for one, two or three vanishing indices is respectively
$1,-(p-1),(p-1)^2$, by summing the remaining units.
At $m=r/D$ the factor is
$m\Kl_3(b\ov{(fD)^3}h_1h_2h_3;m)$ by the Chinese remainder
theorem. By \cite[Lemma~20.1]{MayI} and $|F_f|\le f^2$,
\[
                 |F_q(\mathbf h;b)|\les qfg .
\]
Counting multiples of $d_i'$ and using $g/\prod_i d_i'\le 1/D$
gives a contribution $\les q f D^{-1}\prod_i\zeta_i$
to \eqref{eq:kl3}. This is $\les q x^{-0.009}$ if $D>x^{0.01}$.
\subsect{Correlation on the squarefree part}
Otherwise $m\ge x^{0.488}$ for large $x$. Fix $h_3\bmod f$
so that the remaining factor at $f$ depends only on
$h_1,h_2$. Put $J=H_1H_2$, $Z=H_3$. Group by
$l=|h_1h_2|$ and $k=|h_3|$. Absorb the divisibility
conditions, the normalized local factors and $G_i/B_i$
into the coefficients. We need the bound
\begin{align}
  &\sum_{\substack{J<l\le4J,\ k\sim Z\\(lk,m)=1}}
           A_l C_k \Kl_3(tlk;m)\notag\\
  &\hspace{25mm}\les JZ
          \left(Z^{-1/2}+m^{1/4}/\sqrt J+m^{-1/4}\right),
          \label{eq:corr}
\end{align}
where $|A_l|\ll\tau(l)$, $|C_k|\ll1$ and $(t,m)=1$.
For $J<2$ this follows from the pointwise bound. Otherwise
apply Cauchy's inequality in $l$. Keep $(l,m)=1$ in the
second factor, majorize the interval by two nonnegative
smooth cutoffs of scales $J,2J$ and expand. The square of
the left side is
\[
 \les J\left(JZ+(1+J/m)\sqrt m
           \sum_{\substack{k,k'\sim Z\\k\ne k'}}(k-k',m)^{1/2}\right)
\]
by \cite[Lemma~20.2]{MayI} with $s=m,r_1=r_2=1$
(see \cite[Corollary~6.26]{Polymath}), using the pointwise
bound on the diagonal. Counting nonzero differences divisible
by each divisor of $m$ bounds the last sum by $Z^2 x^{o(1)}$.
This proves \eqref{eq:corr}.

Return to \eqref{eq:kl3} and sum over at most $f$ classes.
Since $\zeta_i/\sqrt{H_i}\le\sqrt{T_i/q}$, the bound is
\[
 \les q f^2 g\left(\sqrt{T_3/q}+\sqrt{T_1T_2}\,q^{-3/4}
                       +m^{-1/4}\right)\ll q x^{-0.028},
\]
using $f^2g\le x^{0.012}$ and $q\ge x^{1/2-o(1)}$.
Thus the total per divided box and modulus is
$O(q x^{-0.008})$. Summing over the moduli and the three
divisors costs in total
$O(Q^2 x^{3\cdot10^{-6}-0.008})$, which saves a power by
\eqref{eq:qrange}.
\end{proof}

\section{Proof of Theorem~\ref{th:primes}}\label{sec:primes}

We finish the argument for the central partitions in
Section~\ref{sec:selection}. Fix a retained box and a
partition. In one group let $u$ be one coordinate and $v$
the product of all remaining coordinates of that group.
Let $n$ be the product of the other group. The resulting
coefficients are bounded, are independent of $q$ and meet
\eqref{eq:sw}. We can use covering dyads for $u,v,n$,
cutting into a bounded number of pieces if needed.
With $M=UV$, $Y=\sqrt{MN}$ we have
\[
  Y\asymp\sqrt x,\qquad
  x^{1/2-\delta}\ll M,N\ll x^{1/2+\delta},\qquad
                      \min(U,V)\gg x^{0.16}.
\]
Thus $\min(U,V)\ge M^{1/5}$, and $M,N$ are in the range
of Corollary~\ref{cor:sw} by the choice of $\delta$.
Also $2Q\le Y^{1+\nu}$ by \eqref{eq:qrange}, and the fixed
$a$ is admissible for sufficiently large $x$. Apply the
corollary with no further cuts to obtain negligible discrepancy
for this box. Summing the boxes, applying
Lemma~\ref{lem:intervals} and the three tests of
Section~\ref{sec:selection}, then using \eqref{eq:primeid},
gives negligible discrepancy for the prime indicator.

\subsect{Endpoints}
For the primes, replacing the coprime average by the count of
all primes on the interval divided by $\ph(q)$ costs at most
$\tau(q)/\ph(q)$ at each modulus. Sum the dyads
\eqref{eq:qrange} and apply Bombieri--Vinogradov
\cite[Theorem~17.1]{IK} for $q\le\sqrt x L^{-B_1}$,
taking $B_1$ sufficiently large. This proves the required
estimate on $(x,y]$, $x\le y\le2x$, with a common $y$,
for $q\le x^{1/2+\delta/2}$.

For the maximum on this interval take a grid with mesh at most
$xL^{-B_3}$ and $O(L^{B_3})$ points. Sum the preceding
estimates with precision increased by $B_3+2$. Between grid
points use monotonicity of both counts. For each modulus the
maximum costs at most one extra $(1+xL^{-B_3})/\ph(q)$,
bounding the increase of the reference on any grid interval.
Take $B_3>A+3$.

We can take $\eta_*=\delta/4$. For \eqref{eq:bv} discard the
initial range up to $xL^{-A-5}$ by counting all integers
in a progression and using $\sum_{q\le x}1/\ph(q)\ll L$.
For the remaining dyads with left endpoint $t$ we have
$x^{1/2+\eta_*}\le t^{1/2+\delta/2}$ for sufficiently large
$x$. Summing their estimates proves \eqref{eq:bv}.
Partial summation gives the log-weighted prime version
with the same $\eta_*$. Prime powers of exponent at least
two cost $\ll x^{1/2+o(1)}$ in total by \eqref{eq:pointcost}
and the divisor bound, apart from the possibility that the
prime power equals $a$, costing $O_a(x^{1/2+\eta_*})$.
The prime number theorem with its classical error term
and the sum of $1/\ph(q)$ give the asserted formula for
$\psi$.

\subsect{Value of the exponent}
At $\gamma=1/5$, \eqref{eq:primeconstants2} gives
$\eta_*=2^{-56}c_7$. Substituting $b_0=10^{-7}$ in
\eqref{eq:modelcost} and using $\sum_{j=3}^7(2j+5)=75$
gives
\[
 \eta_*=\frac{2^{-131}}{5\cdot 10^7}
                \prod_{j=1}^5 A_j^{-(6-j)} .
\]
Since $5\cdot 10^7<2^{26}$, we obtain from \eqref{eq:cost}
\[
  \log_2(1/\eta_*)<
  157+\sum_{j=1}^5(6-j)b(2^j)
  =4\,323\,714\,260\,952\,424
  <2^{52}.
\]
In particular $\eta_*>2^{-2^{52}}$. This proves
Theorem~\ref{th:primes}, subject to Theorem~\ref{th:bil}
proved below.

\appendix
\section{Boxes with groups of directions}\label{sec:boxes}

We prove Theorem~\ref{th:bil} in these appendices. We
follow Pei \cite[\S\S3--4]{Pei} in reducing the problem to
concentration of certain Fourier coefficients. We give
the argument with three shifts from \cite[\S\S2--7]{Shears},
including a proof of the graph estimate with a smaller cost.

At row $m$ the relevant frequencies satisfy
$\|m\xi/p-b\|\ll X^\eps/N$, with $\|\cdot\|$ now denoting
distance to the nearest integer on the circle. Shifting $x$
by a small multiple of $m$ almost acts by a scalar on
these frequencies. It moves every slope in a group by the
same amount. Our first task is to exploit such shifts to
take a difference in $x$ while holding $m$ fixed.

Concatenation relates averages of box norms in different
directions. For the qualitative theory see Tao and Ziegler
\cite{TaoZiegler}. The finite inequalities below use the
one-step argument of Kravitz, Kuca and Leng
\cite[Lemma~6.1]{KKL}, extending the subgroup inequality of
Kuca \cite[Lemma~2.2]{Kuca}. For a finite abelian group $K$ and a nonempty
finite multiset $A$ in $K$, let $\mu_A$ be the law of $a'-a$
for independent uniform samples from $A$. All sums and
differences of multisets count multiplicities. Given a list
$\cK=(A_1',\ldots,A_k')$, draw $u_i$ independently with
law $\mu_{A_i'}$, and put
\[
 D_u F(z)=\prod_{\omega\in\{0,1\}^k}
           \cC^{|\omega|}F(z+\omega\cdot u),\qquad
 \B_{\cK}(F)=\E_{z,u}D_u F(z).
\]
Here $z$ is independent and uniform in $K$. With an empty
list this is $\E_z F(z)$. For $k\ge1$ it is nonnegative.
Indeed, for any one entry $A$ and the remaining list $\cK'$
we have
\begin{equation}\label{eq:square}
 \B_{\cK',A}(F)
  =\E_{z,u'}\abs{\E_{a\in A}D_{u'}F(z+a)}^2.
\end{equation}

\begin{lem}[One vertex and one separation]\label{lem:split}
For $k\ge1$, an arbitrary function $S$ and $1$-bounded
functions $f_\omega$ at the nonzero vertices,
\begin{equation}\label{eq:vertex}
 \abs{\E_{z,u}S(z)\prod_{\omega\ne0} f_\omega(z+\omega\cdot u)}^{2^k}
       \le \B_{\cK}(S).
\end{equation}
Let $\cK(n)$ have length $s-1\ge0$, let $A(n)$ be another
entry, and let $n$ be uniform on a finite set. Put
$h\sim\mu_{A(n)}$, take $u$ from $\cK(n)$ independently
given $n$, and form
\[
  I=\E_{n,z,u,h} F(z)G(z+h)
     \prod_{\omega\ne0}F_\omega(z+\omega\cdot u)
                       G_\omega(z+h+\omega\cdot u).
\]
For fixed $1$-bounded functions at these vertices and
independent copies $n_0,n_1$,
\begin{equation}\label{eq:split}
 |I|^{2^{2s-1}}
 \le \E_{n_0,n_1}
 \B_{\cK(n_0),\,\cK(n_1),\, A(n_0)-A(n_1)}(F).
\end{equation}
\end{lem}

The first inequality is \cite[(A.2)]{Pei}. The second
is the mixed version of \cite[(A.3)]{Pei}, the finite
form of \cite[Lemma~6.1]{KKL}. We give the argument
to keep track of the cost when only part of a list varies.
\begin{proof}
In \eqref{eq:vertex} write $u_i=a_i'-a_i$ and translate $z$
by $\sum_i a_i$. Each argument now uses one sample from
each pair. In the first coordinate, average separately in
$a_1$ and $a_1'$. Bound the product on the face containing
$a_1'$ by one and apply Cauchy's inequality in the remaining
variables. This replaces that face by a conjugated copy of
the face containing $a_1$, with an independent sample. Repeat
for all coordinates. The final product is exactly the box
of $S$ after undoing the translation.

For the second assertion translate $z$ by $-h$ and
use the symmetry of the law of $h$. Then $I=\E_z G(z)Q(z)$,
where
\[
 Q(z)=\E_{n,h,u} F(z+h)
        \prod_{\omega\ne0}
             F_\omega(z+h+\omega\cdot u)G_\omega(z+\omega\cdot u).
\]
Cauchy's inequality gives $|I|^2\le\E_z|Q(z)|^2$.
Open this square with independent choices indexed by $0,1$.
For fixed $n_0,n_1,h_0,h_1$ the result is a mixed box on
the two remaining lists with initial vertex
$F(z+h_0)\ov{F(z+h_1)}$. Vertices using both lists carry
the constant one. At every other nonzero vertex the two
factors combine into one function, independent of the
increments on these lists. Apply \eqref{eq:vertex} in
$2(s-1)$ directions and Jensen's inequality, then
translate the base by $-h_0$. The law of $h_1-h_0$ is
$\mu_{A(n_0)-A(n_1)}$. This gives \eqref{eq:split} since
$2\cdot2^{2(s-1)}=2^{2s-1}$. For $s=1$ the opened square
already gives the right hand side after translation.
\end{proof}

In particular \eqref{eq:split} applies to a pure box,
with $I=\E_n\B_{\cK(n),A(n)}(F)$. For such a box, if further
entries are independent of $n$, leave them in place in
\eqref{eq:split}. Condition on their steps $w$, use the
inequality for $D_w F$ and average by Jensen's inequality,
since $D_u(D_wF)=D_{u,w}F$.

\subsect{Directions on a product group}
Assume \eqref{eq:range} for some $0<\eps<1/16$, with fixed
$\gamma$. In the proof of concentration, $\ell\ge2$ will
denote the initial number of directions. Set
\[
 H=\Z/\lceil10M\rceil\Z,\quad K=H\times\F_p,\quad
 T=\left\lfloor\frac{M}{100(\ell+2)}\right\rfloor,\quad
 R=\lfloor X^{\gamma/4}\rfloor .
\]
We take $X$ sufficiently large. In particular $R=o(T)$
and $MR=o(p)$. Representatives of $H$ begin at zero. Put
\[
 A(\theta,n)=\{(w,-(\theta+n)w):1\le w\le T\}\subset K
       \qquad(\theta\in\F_p,\ 1\le n\le R).
\]
Take an ordered list of nonempty groups of slopes.
Within a group use the same shift $n$ for every slope.
The shifts of distinct groups are independent and uniform
in $[1,R]\cap\Z$. After choosing the shifts use the entries
$A(\theta,n)$ and independent increments as above. Write
$\mathbf s$ for this grouped list, including its slopes,
and $k$ for the total number of entries. Repetitions are
allowed. We use
\begin{align}
 \B_{\mathbf s}(F)&=\E_n\B_{\cK(n)}(F),\notag\\
 \Lambda_{\mathbf s}(V)&=\E_{n,z,u}
       V(z)\prod_{\omega\ne0} f_\omega(z+\omega\cdot u)
       =\langle V,Z\rangle.                                      \label{eq:mixedapp}
\end{align}
Here $n$ stands for all the shifts, and the $f_\omega$ are
arbitrary fixed $1$-bounded functions on $K$, independent
of the shifts and increments. The inner product is normalized
and linear in the first entry. The dual function $Z$ is
$1$-bounded. For $k\ge1$ we have by \eqref{eq:vertex}
\begin{equation}\label{eq:dual}
       |\langle S,Z\rangle|^{2^k}\le\B_{\mathbf s}(S)
\end{equation}
for every $S$.
We write $\Delta_y F(m,x)=F(m,x+y)\ov{F(m,x)}$ for a
horizontal difference. Bounds may depend on the fixed list
sizes, $\gamma,\eps$ and other fixed exponents, uniformly
in the slopes, shifts and vertex functions.

\section{Removing one direction with three shifts}\label{sec:shifts}

Select a group of size $s$ and remove one of its slopes.
Replace what is left of this group by three copies, each
with its own independent shift. Drop empty groups and
leave the other groups alone. Write $\mathbf s'$ for the
resulting list. We use $s$ locally for the chosen group
size, independently of the order in Theorem~\ref{th:bil}.

\begin{lem}\label{lem:three}
For any $1$-bounded $W$ and fixed functions in \eqref{eq:mixedapp},
there are mixed boxes on the new list with
\[
  B=\E_{|y|\le8MR}|\Lambda'_{\mathbf s',y}(\Delta_y W)|
\]
such that
\begin{align}
 |\Lambda_{\mathbf s}(W)|^{2^{4s-2}}&\ll R^{-2}+\sqrt B
                         &&(s\ge2),\label{eq:three}\\
 |\Lambda_{\mathbf s}(W)|^2&\ll R^{-1}+X^{o(1)}B
                         &&(s=1).\label{eq:single}
\end{align}
The new vertex functions may depend on $y$, and are independent
of the shifts and increments in the new list. If the list is
empty we use $\E_z\Delta_y W(z)$.
\end{lem}

\begin{proof}
Let $w$ be the increments outside the chosen group, including
in their law the average over the other shifts. Index the
vertices by $(\omega,\nu)$, with $\omega$ in the chosen group.
Set
\[
 F_w(z)=W(z)\prod_{\nu\ne0} f_{0,\nu}(z+\nu\cdot w).
\]
For fixed $w$, combining the other factors in the same way
gives the mixed product $I$ in Lemma~\ref{lem:split}, with
$F=F_w$ and the slope $\theta$ being removed in the last
entry.

\emph{One slope in the group.}
Here the other face gives a single $1$-bounded $G_w(z+h)$,
with $h=(t,-(\theta+n)t)$. The first coordinate $t$ is
independent of $n$ and has point masses at most $1/T$.
As in the proof of \eqref{eq:split} translate to put
$G_w$ at the base, but this time apply Cauchy's inequality
in $w,t,z$, keeping just $n$ inside the square. Thus
\[
 |\Lambda_{\mathbf s}(W)|^2
  \le \E_{w,t,z}\abs{\E_n F_w(z+(t,-(\theta+n)t))}^2
  = \E_{t,n_0,n_1}\E_{w,z}\Delta_{(n_1-n_0)t}F_w(z).
\]
The inner average for fixed $y=(n_1-n_0)t$ is a mixed box
of $\Delta_y W$ on the other groups. We take its modulus
after the average in $w$. The atom at zero has mass at
most $1/R+1/T$. Each $y\ne0$ has at most $2\tau(|y|)$
choices of $t$, and each difference $n_1-n_0$ has probability
at most $1/R$. This proves \eqref{eq:single} since
$|y|\le RT$, $T\asymp_\ell M$ and $\tau(|y|)=X^{o(1)}$.
With other slopes in the same group, those slopes would
still use the two shifts. The constraint $n_1-n_0\mid y$
would then prevent independent averaging. This is where
we use a third shift.

\emph{The two separations for $s\ge2$.}
For fixed $w$, apply \eqref{eq:split} to the mixed product
and then apply the pure case of \eqref{eq:split} to the
new difference, varying just one of the two indices and
conditioning on the other. At each application precisely
$s$ entries depend on the index being separated. The result,
with $E_i=A(\theta,n_i)$, has the three copies of the
remaining $s-1$ slopes, with independent $n_0,n_1,n_2$,
and one further entry
\[
                   \cA=(E_0-E_2)-(E_1-E_2).
\]
The two samples from $E_2$ are independent for fixed $n_2$.
The total power on the left, taking the average in $w$ by
Jensen's inequality, is $(2^{2s-1})^2=2^{4s-2}$.

\emph{Conditioning on the first coordinate.}
Keep $n_0,n_1,n_2$ fixed. For one sample from $\cA$ write
$(v,-\theta v+\beta)$ for its coordinates and $\pi(v,\beta)$
for its probability. Put $\pi_1(v)=\sum_\beta\pi(v,\beta)$.
Use \eqref{eq:square} with this last entry. If $u$ denotes
the increments of the three copies, the inner average in
\eqref{eq:square} is now applied to $D_u F_w$. Condition on
$v$ inside the square and apply Jensen's inequality. After
expanding the conditional square and translating the base,
we get a horizontal difference with weights
\begin{equation}\label{eq:lambda}
 \lambda(y)=\sum_{v:\pi_1(v)>0}
       \frac{\sum_\beta\pi(v,\beta)\pi(v,\beta+y)}{\pi_1(v)} .
\end{equation}
In particular $\sum_y\lambda(y)=1$ and
$\lambda(y)\le\sum_v\max_\beta\pi(v,\beta)$.

More explicitly, the bound is the average over the triple of
shifts of
\[
       \sum_y \lambda(y)\,\E_{w,u,z}D_u(\Delta_y F_w)(z).
\]
We have used the symmetry of $\lambda$ to choose the order
of the difference. Expanding $\Delta_y F_w$ gives
$\Delta_y W$ at the origin and $1$-bounded functions of the
other vertex arguments. Thus the inner average, denoted by
$J(n_0,n_1,n_2,y)$, has the new mixed form, with just the
three shifts still fixed. It is nonnegative by
\eqref{eq:square}, applied for each $w$ to one of the
$3(s-1)>0$ entries of the three copies. Hence
\begin{equation}\label{eq:japp}
 \E_{n_0,n_1,n_2}|J(n_0,n_1,n_2,y)|
             =|\Lambda'_{\mathbf s',y}(\Delta_y W)|.
\end{equation}

\emph{Counting the spacings.}
Write $a=n_0-n_2$, $b=n_1-n_2$ and $D=\max(|a|,|b|)$.
For $D>0$ put $g=\gcd(a,b)>0$. The four samples in
$[1,T]$ defining one element of $\cA$ satisfy
\begin{equation}\label{eq:spacing}
 v=w_0-w_2-w_1+w'_2,\qquad
 \beta+n_2v=-aw_0+bw_1.
\end{equation}
All first coordinates here lift uniquely, and the second
relation after removal of $\theta$ has size $O(MR)=o(p)$.
For fixed $v,\beta$ there are $O(1+Tg/D)$ choices of
$w_0,w_1$, since the step in a fibre has maximum coordinate
$D/g$. This includes the case of one zero coefficient. There
are at most $T$ choices for the other two samples. Since
$D\le R=o(T)$, division by $T^4$ and summation over $v$ give
\begin{equation}\label{eq:spacingcost}
                \lambda(y)\ll \frac{g}{MD},\qquad |y|\le8MR
\end{equation}
on the support, with $y$ lifted to the integers.

If $D=0$, which has probability $R^{-2}$, bound the whole
average by one. For $D>0$, condition on $n_2$ and write
$(a,b)=g(a',b')$ as a multiple of a primitive pair.
There are $O(h)$ primitive pairs of height
$h=\max(|a'|,|b'|)$, with at most $R/h$ multiples.
Consequently
\[
 \mathbb P(D>0,\ Rg/D>L)\ll L^{-1}\qquad(L\ge1)
\]
by summing over $h<R/L$. On the remaining triples with $D>0$
the weights in \eqref{eq:spacingcost} are $O(L/(MR))$.
Using \eqref{eq:japp}, the whole bound is
$O(R^{-2}+L^{-1}+LB)$. Take $L=B^{-1/2}$, or let $L$ tend
to infinity if $B=0$.
\end{proof}

\section{Rational approximation on a graph}\label{sec:graphs}

Suppose there is one chosen frequency $f(m)\in\F_p$ on each
of a set of rows $m\sim M$. Suppose also that $m f(m)/p$ is
close to the same $b\in\T$ on all these rows. We prove that
many additive cubes on this graph force at least one of the
frequencies to be close to a rational of small denominator.
When $b\ne0$, one needs both the denominators and the errors
in this assertion.

We follow Pei \cite[Lemma~3.4, \S\S3.3--3.5 and
Appendix~C]{Pei} in passing from cubes to short relations
in disjoint blocks of coordinates. Two changes reduce the
dimension. We group the faces by a missing direction. We
then test the real errors against short integer relations
in the kernel of a differentiation operator. The two
preimages we need can be chosen separately, one integral
and one small. This gives a cube of dimension $k(k+2)$
and the approximation at its base. The resulting lemma
also supplies the input used in \cite[Lemma~4.1]{Shears}.

For a partial map $f:H\to\F_p$ let $p_k(f)$ be the
probability that a uniform cube $(m+\omega\cdot h)_\omega$
in $H$, with all $k+1$ parameters independent, lies in the
domain of $f$ and satisfies
\[
             \sum_\omega(-1)^{|\omega|} f(m+\omega\cdot h)=0.
\]
Use the group $H$ of Appendix~\ref{sec:boxes},
the range \eqref{eq:range} and the constants
\begin{equation}\label{eq:graphpar}
        n_k=k(k+2),\qquad \beta_k=1/(8k^2),\qquad
                   G_k=(k+2)^{n_k-k}.
\end{equation}

\begin{lem}\label{lem:graph}
Let $k\ge1$, $u>0$, $L\ge1$ and suppose
\[
 L>G_k u,\qquad L\eps\le\gamma\beta_k,\qquad
 D>1+kL.
\]
If $f$ is defined on a subset of $m\sim M$, with
$\|m f(m)/p-b\|\ll X^\eps/N$ there for a common $b\in\T$,
and $p_k(f)\gg X^{-u\eps}$, then for large $X$ some $m$ in
the domain and integers $q,a$ satisfy
\[
      1\le q\le X^{D\eps},\qquad
      \norm{f(m)/p-a/q}\le X^{D\eps}/(MN).
\]
The estimates are uniform in $b$.
\end{lem}

For comparison, the dimension in \cite[Lemma~4.1]{Shears}
is $k(k(k+1)/2+2)\ge n_k$. Each factor in its product for
$G_k$ is $2+\binom{l}{k-1}\ge k+2$ for $l\ge k$.
Its upper bound on $L\eps$ is smaller and its lower bound
on $D$ is at least as large. Thus the present statement
implies that lemma with its original parameters.

\subsect{Extending cubes}
For $l\ge k$ call an $l$-cube good if it lies in the domain
and the alternating sum of $f$ on every $k$-face is zero.
Write $p_l$ for its probability, so $p_k=p_k(f)$. For
$I\subseteq [l]=\{1,\ldots,l\}$ of size $k-1$, let
\[
     V_I(m)=\sum_{A\subseteq I}(-1)^{|A|}
                         f\Big(m+\sum_{i\in A}h_i\Big).
\]
For each $j=1,\ldots,k$ form the vector $V^{(j)}$ of
\emph{all} the $V_I$ with $j\notin I$. Given all steps except
$h_j$, let $\pi_j(v)$ be the probability over $m$ that this
vector is defined and equals $v$. On a good cube we have
\[
                 V^{(j)}(m)=V^{(j)}(m+h_j).
\]
The two bases in this equality are independent. Thus the
probability of a good cube with
$\pi_j(V^{(j)}(m))<p_l/(2k)$ is at most
$\sum_{\pi_j(v)<p_l/(2k)}\pi_j(v)^2\le p_l/(2k)$.

After these $k$ exclusions there remains a set of good cubes
of measure at least $p_l/2$. For fixed steps each of the $k$
vectors has at most $2k/p_l$ retained values. Together they
determine all $V_I$ since $|I|=k-1$. By Cauchy's inequality
on their joint values, then Jensen's inequality over the
steps, two independent bases $m,m'$ with the same steps give
retained cubes with equal vectors with probability at least
\[
                    (p_l/2)^2(p_l/(2k))^k .
\]
On each good cube $V_I$ is unchanged on passing to a parallel
face, by shifting one index outside $I$ at a time. Hence the
two cubes together give a good cube with new step $m'-m$.
The change of variables from $m,m'$ to $m,m'-m$ preserves
uniform measure. For $n=n_k$ we conclude that
\begin{equation}\label{eq:extend}
                p_n\gg_k p_k^{G_k}.
\end{equation}

\subsect{Testing the real errors}
Write $B=k+2$, $n=kB$ and
\[
        Y=X^{L\eps}\le M^{\beta_k},\qquad
        \lambda=\frac{1+1/(4k)}{k+1}.
\]
In this appendix $Y$ only denotes this threshold.
For integers $h_i$ define
$D_h=\sum_{i=1}^n h_i\partial_{z_i}$ and write
$z_A=\prod_{i\in A}z_i$, $h_A=\prod_{i\in A}h_i$.

\begin{lem}\label{lem:primitive}
Except for $O_k(M^n Y^{-1}X^{o(1)})$ vectors
$h\in[-M,M]^n\cap\Z^n$, there is a positive integer
$R_0\le k!Y$ with the following property.
Let $1\le r\le k$. Given $w_A\in\T$ for $|A|=r-1$ and
real $e_I$ for $|I|=r$ with
\begin{equation}\label{eq:integerprim}
  e_I=\sum_{i\in I}h_i w_{I\setminus\{i\}}\pmod1,\qquad
            M^{r\lambda}\max_I|e_I|\le c_k ,
\end{equation}
where $c_k>0$ is a sufficiently small constant, we have
\begin{equation}\label{eq:realprim}
                 \|R_0 w_A\|\ll_k \frac{R_0Y}{M}\max_I|e_I|
                 \qquad(|A|=r-1).
\end{equation}
\end{lem}

\begin{proof}
Assume that all $h_i\ne0$ and $\prod_i (M/|h_i|)\le Y$.
The cost of the latter exclusion follows by summing
$\prod_i(M/|h_i|)$ over nonzero coordinates, at most
$O_k(M^n(\log M)^n)$. Fix disjoint sets $U,V$ of size
$2k-1$ each, possible since $n\ge4k-2$. Set
\[
                 R_0=k!\gcd(|h_U|,|h_V|).
\]
We can impose $R_0\le k!Y$. Indeed $|h_U|$ has at most
$X^{o(1)}$ divisors $d>Y$, and for each the proportion
of choices with $d\mid h_V$ is $O_k(\tau_{2k-1}(d)/d)$.
Distribute the factors of $d$ between the $2k-1$
nonzero coordinates to obtain this bound, with $\tau_j$
the ordered $j$-fold divisor function.

\emph{A right inverse.}
Choose $C\subseteq[n]\setminus A$ of cardinality $r$. Put
\[
 E_t=\binom rt^{-1}\sum_{\substack{I\subseteq C\\ |I|=t}}
               \frac{z_I}{h_I},\qquad
 P_C=\sum_{b=0}^{r-1}\frac{(-1)^b}{(b+1)!}
               E_{b+1}D_h^b z_A .
\]
Each index set of size $t-1$ has $r-t+1$ extensions, so
$D_hE_t=tE_{t-1}$. The product rule now gives $D_hP_C=z_A$
by telescoping. The disjointness of $A,C$ gives
multiaffinity. Since $(b+1)!\binom r{b+1}$ divides $r!$,
the polynomial $k!h_C P_C$ is integral.

In fact for $I\subseteq A\cup C$ of size $r$ the coefficient,
with $b=|A\setminus I|$, is
\[
 [z_I]P_C=\frac{(-1)^b}{r\binom{r-1}b}
           \frac{h_{A\setminus I}}{h_{I\setminus A}} .
\]
For unit weights $h_i=1$ this is the inverse of the
inclusion matrix on the $2r-1$ indices of $A\cup C$,
with rows of size $r-1$ and columns of size $r$.
See Azimi, Bapat and Farrokhi \cite[\S2, Lemma~2.2]{AzimiBF}
for the general formula and \cite{BapatInc} for earlier
work on these inverses.

Each of $U,V$ contains an admissible $C$, since
$|A|=r-1$. Thus $k! h_U z_A$ and $k! h_V z_A$ both have
integral primitives. By B\'ezout, $R_0 z_A$ has an integral
primitive $P_0$. On the other hand $P_1=R_0 P_C$ is a
real primitive of the same monomial with
\[
              |[z_I]P_1|\ll_k R_0Y/M .
\]
In fact $|h_I|\ge M^{b+1}/Y$ for every denominator of
$E_{b+1}$, and the coefficients of $D_h^b z_A$ are
$O_k(M^b)$. No size bound for $P_0$ is needed.

\emph{Eliminating variables in the kernel.}
Over the reals the kernel in degree $r$ on multiaffine
polynomials is spanned by the products of $r$ differences
$z_i/h_i-z_j/h_j$ using $2r$ distinct indices. These
products lie in the kernel by the product rule. After
rescaling the variables this spanning property follows from
the basis of Frankl and Graham \cite{FranklGraham} as presented
by Filmus \cite[Lemma~2.3]{Filmus}. We give a direct proof.
Start at degree zero with the empty
product. For $r\ge1$ and $2r-1$ variables, the right inverse
above proves surjectivity and the dimensions agree. For
$m\ge2r$ variables write a kernel element as $P_0+z_mP_1$.
Then $P_1$ is in the kernel in degree $r-1$ on the first
$m-1$ variables. In its expansion by induction, multiply
each product by $z_m-h_m z_i/h_i$ using any one of the
first $m-1$ indices outside its $2r-2$ indices. Subtract
the resulting combination. This eliminates $z_m$, so
induction on $m$ finishes the proof.

\emph{A box of integer points.}
For a block of $B$ coordinates write $h'$ for the restriction
of $h$. Put
\[
 a_0=\frac{1-1/(8k^2)}{k+1},\qquad
                   U_0=M^{a_0},\quad T_0=\lfloor M^\lambda\rfloor.
\]
Except for a proportion $O_k(M^{-1}U_0^{B-1})=O_k(M^{-1/(8k^2)})$,
no nonzero integer vector of maximum norm at most $U_0$ is
orthogonal to $h'$. Indeed for a primitive vector of norm $u$
one can eliminate a coordinate of modulus $u$. The other
coordinates of $h'$ satisfy a congruence with a surjective
linear form modulo $u$, giving $u^{B-2}$ classes, each with
$O_k((M/u)^{B-1})$ lifts. Sum over $O_k(u^{B-1})$ primitive
vectors for each $u$. Taking out the exceptions for all
blocks still costs $O_k(M^n/Y)$ vectors $h$.

On the integer points $x$ of $[0,T_0]^B$, some value of
$h'\cdot x$ occurs $\gg_k T_0^{B-1}/M$ times. In affine
dimension at most $B-2$, there would be only
$O_k((T_0/U_0)^{B-2})$ points of that fibre. Indeed they are
separated by more than $U_0$, so one can compare the volumes
of disjoint balls of radius $U_0/2$ in their affine span.
This is impossible since
\[
           \lambda+(B-2)a_0=1+\frac{1}{8k(k+1)}>1 .
\]
Hence differences of these points give $B-1$ independent
integer vectors of maximum norm at most $T_0$ orthogonal to
$h'$.

In each product of differences above, extend the $r$ pairs
to disjoint blocks of size $B$, possible since $n=kB$.
Expand each factor in the short integer forms on its block.
The products are multiaffine and integral, with coefficients
$O_k(T_0^r)$, and span the kernel.

\emph{Duality.}
For a homogeneous multiaffine $P$ of degree $r$ put
$\langle P,e\rangle=\sum_I [z_I]P\,e_I$ in $\R$.
For integral $P$ equation \eqref{eq:integerprim} gives
\[
       \langle P,e\rangle=\sum_{|A'|=r-1}
                   [z_{A'}](D_h P)\,w_{A'}\pmod1 .
\]
On each short integer generator of the kernel the left
side is thus an integer, and it has modulus less than one
by the choice of $c_k$. The real linear functional therefore
vanishes on the whole real kernel. Since $P_0-P_1$ is in
this kernel, we have
\[
                R_0 w_A=\langle P_0,e\rangle
                          =\langle P_1,e\rangle\pmod1 .
\]
Only the first equality uses the congruence, and its
coefficients are integral. The size of $P_1$ gives
\eqref{eq:realprim}.
\end{proof}

\subsect{Descending on the degree}
\begin{proof}[Proof of Lemma~\ref{lem:graph}]
By \eqref{eq:extend} and $L>G_k u$ we have
$Y^{-1}X^{o(1)}=o(p_n)$. On a cube
in the domain each step lifts to $[-M,M]$, and parallel
edges have the same integer difference since $|H|>2M$.
The probability of excluded steps in Lemma~\ref{lem:primitive}
is $O_k(Y^{-1}X^{o(1)})$. Choose a good $n$-cube with the required
steps, with integer vertices $m_I=m+\sum_{i\in I}h_i$.

On the circle write $f(m_I)/p=\sum_{A\subseteq I}u_A$ by
M\"obius inversion. For $|A|\ge k$, $u_A=0$ by summing
alternating sums on parallel $k$-faces. Differencing
$m_If(m_I)/p-b$ on each nonempty set $I$ gives
\[
 \left\|m_Iu_I+\sum_{i\in I} h_i u_{I\setminus\{i\}}\right\|
             \ll_k X^\eps/N .
\]
In fact the constant $b$ cancels and the contribution from
$h_i$ is $h_i(u_I+u_{I\setminus\{i\}})$. We claim
\begin{equation}\label{eq:duallift}
       \|R_0^j u_A\|\ll_k (R_0Y)^j X^\eps/(MN)
                    \qquad(|A|=k-j,\ 0\le j\le k).
\end{equation}
The case $j=0$ is immediate. Suppose $r=k-j>0$.
In Lemma~\ref{lem:primitive} take $w_A=R_0^j u_A$
for $|A|=r-1$. For the centred representatives $e_I$ in
\eqref{eq:integerprim}, the differenced relations and
\eqref{eq:duallift} in degree $r$ give
\[
                \max_{|I|=r}|e_I|\ll_k (R_0Y)^j X^\eps/N .
\]
Since $R_0\ll_k Y$, $X^\eps\le Y\le M^{\beta_k}$ and
$M\le N$, we have
\[
 M^{r\lambda}\max_I|e_I|
      \ll_k M^{-3/(4(k+1))+(2k-1)/(8k^2)}=o(1).
\]
Thus \eqref{eq:realprim} proves the claim at $j+1$.
At the base take $q=R_0^k$ and use $u_\varnothing=f(m)/p$.
Dividing by $q$ yields, for some integer $a$,
\[
       \norm{f(m)/p-a/q}\ll_k Y^k X^\eps/(MN),
                 \qquad q\ll_k Y^k .
\]
The strict inequality $D>1+kL$ absorbs the constants.
\end{proof}

\section{Projecting the dual function}\label{sec:projection}

Write $V_m(x)=V(m,x)$ and
$\wh V_m(\xi)=\E_x V_m(x)e_p(-\xi x)$.
We consider functions vanishing outside $m\sim M$ with
\begin{equation}\label{eq:support}
 \wh V_m(\xi)\ne0\quad\Longrightarrow\quad
 \norm{m\xi/p-b}\le C X^\eps/N .
\end{equation}
Here $b\in\T$ is common to the rows and $C\ge1$ is fixed.
For $d\ge0$ define
\begin{align}
 \cR(d)&=\left\{\xi\in\F_p:
      \norm{\xi/p-a/q}\le\frac{X^{d\eps}}{MN}
      \text{ for some }1\le q\le X^{d\eps},\ a\in\Z\right\},
       \label{eq:arcs}\\
 \mathcal E_d(V)&=\E_{m\in H}
          \sum_{\xi\in\cR(d)}|\wh V_m(\xi)|^2 .                 \label{eq:massapp}
\end{align}
We retain the factor $1/|H|$ even on the supported rows.
By counting fractions and using $p/(MN)\le X^{2\eps}$,
\begin{equation}\label{eq:rsize}
                         |\cR(d)|\ll X^{(3d+2)\eps}.
\end{equation}

The next step in the recursion requires small individual
Fourier coefficients. Simply deleting the largest ones from
$V$ can make its supremum norm too large for
Lemma~\ref{lem:three}. Instead we use a projection of $Z$
in \eqref{eq:mixedapp}. There are two scales. The larger one
is needed to find a rational frequency on a graph. The
smaller one controls the mass that we ask to be small in
\eqref{eq:massapp} after taking a difference.

\subsect{A bounded multiplier}
Fix $D\ge1$ with
\begin{equation}\label{eq:tiny}
              (2^k+10)(D+1)\eps\le\gamma/2 .
\end{equation}
Let $\phi$ be a smooth function between zero and one on
$\R$, equal to one on $[-1,1]$ and zero outside $[-2,2]$.
Denote by $\phi_w$ the periodization of $\phi(t/w)$.
Set $w=CX^\eps/N$, $Q=X^{D\eps}$ and $v=Q/(MN)$.
For $1\le Q_1\le Q$ consider
\begin{equation}\label{eq:cut}
 P_{m,Q_1}(t)=\phi_w(mt-b)
       \sum_{\substack{a/q\bmod 1\ {\rm reduced}\\q\le Q_1}}
           \phi_v(t-a/q).
\end{equation}
The width $v$ is kept the same for all $Q_1$. By
\eqref{eq:tiny} the bumps at different fractions are disjoint.

\begin{lem}\label{lem:cut}
For $m\sim M$, the sum of the absolute values of the
Fourier coefficients of $P_{m,Q_1}$ is $O_\phi(\tau(m)^2)$.
The same bound holds for
$P_m=\phi_w(m\,\cdot-b)-P_{m,Q}$.
\end{lem}

\begin{proof}
The first factor has Fourier norm $O_\phi(1)$ by the
rapid decay of the Fourier transform. Fractions contributing
to the product have
$\norm{ma/q-b}\le 2w+2mv$. Since $Q^2(w+mv)=o(1)$,
all their values $ma/q$ agree modulo one by spacing. If
there is one such value, write it as a reduced fraction $c/d$.
We may sum over all fractions with $ma/q=c/d\bmod 1$,
since the additional summands give zero in the product.

Write $e=\gcd(m,q)$. Then $q=de$, $e\mid m$ and
$(m/e,d)=1$. For a fixed admissible $e$ the numerator
satisfies
\[
            (m/e)a\equiv c\bmod d,\qquad (a,e)=1 .
\]
This determines one class modulo $d$ before the coprimality
condition, also when $d=1$. Apply M\"obius inversion to that
condition. For each divisor $f\mid e$ the constraint $f\mid a$
either gives no terms or leaves one class modulo $df$,
since any contributing $f$ is coprime to $d$. The fractions
then form a translate of the subgroup of order $e/f$.

For a translate of a subgroup of order $h$, summing the
bumps retains only Fourier indices divisible by $h$. The
Fourier norm of their sum is therefore at most
\[
       O_\phi\left(\sum_{n\in\Z} hv(1+hv|n|)^{-2}\right)
                 \ll_\phi 1+hv\ll 1 ,
\]
since $hv\le Qv=o(1)$. There are at most $\tau(m)^2$
choices of $e,f$. Multiplying Fourier series proves the
lemma.
\end{proof}

All these multipliers evaluated at $t=\xi/p$ act on the
physical row with supremum norm at most $X^{o(1)}$.
Indeed each Fourier mode of the multiplier acts by a
translation in $x$, and $\tau(m)=X^{o(1)}$ uniformly here.

\subsect{A divisibility on a rational cube}
The next estimate concerns a full set of frequencies in
each row. Selecting one frequency per row here would
lose the size of that set.

\begin{lem}\label{lem:packet}
Suppose $b=0$, \eqref{eq:tiny} holds and $1\le d\le D$.
Let $S$ vanish off $m\sim M$, with $\|S\|_\infty\le X^{o(1)}$.
Suppose each $\xi$ in the support of $\wh S_m$ satisfies
$\norm{m\xi/p}\le2w$ and
\[
 \norm{\xi/p-a/q}\le 2v,\qquad
             (a,q)=1,\qquad X^{d\eps}<q\le Q .
\]
Then $\B_{\mathbf s}(S)\le X^{-d\eps+o(1)}$.
\end{lem}

\begin{proof}
Since $\|ma/q\|\le2w+2mv=o(1/q)$, every such $q$ divides
$m$. Fix the increments of the box and the base row $m$.
A nonzero average over $x$ requires a choice of one frequency
at each vertex with zero alternating sum in $\F_p$, by
Fourier expansion. The alternating sum of the corresponding
fractions must be integral. Its denominator is at most
$Q^{2^k}$ and its distance to an integer is at most
$2^{k+1}v$, with $2^{k+1}vQ^{2^k}=o(1)$ by \eqref{eq:tiny}.
In particular the denominator at the origin satisfies
\begin{equation}\label{eq:lcm}
       q\mid \operatorname{lcm}_{\omega\ne0}m_\omega,
                  \qquad q\mid m .
\end{equation}
All $m_\omega$ lie in $(M,2M]$. The increments of the
first coordinate lift to integers $h_i\in[-M,M]$ with
$m_\omega=m+\omega\cdot h$ over the integers. Indeed
differences along parallel edges agree modulo $|H|>2M$.

Condition on $m$ and the shifts. For each prime power
$l^e\parallel q$ at least one nonzero $\omega$ must have
$\omega\cdot h=0\bmod l^e$. Each choice of $\omega$ gives
exactly $(l^e)^{k-1}$ solutions modulo $l^e$, since some
coefficient is one. By the Chinese remainder theorem the
number of classes of $h$ modulo $q$ is at most
\[
                 (2^k-1)^{\omega(q)}q^{k-1},
\]
where $\omega(q)$ counts the distinct prime factors.
Each class has $O_k((M/q)^k)$ lifts in the box since
$q\le M$. The increments are independent and each first
coordinate has point masses $O_\ell(1/M)$. Thus for given
$q$ the probability is at most $q^{-1}X^{o(1)}$. There
are only $\tau(m)$ choices of $q$ in \eqref{eq:lcm}.
For all increments that pass this test we bound the
average over $x$ by $\|S\|_\infty^{2^k}=X^{o(1)}$,
which proves the result.
\end{proof}
\subsect{The dual projection}
\begin{prop}\label{prop:dual}
Fix $r\ge1$ and $a\ge4r$. Set
\begin{equation}\label{eq:graphcost}
 u=2^{k+1}a,\qquad L=1+uG_k,\qquad D=2+kL.
\end{equation}
Assume \eqref{eq:tiny} and $L\eps\le\gamma\beta_k$.
Take $d=D$, or, if $b=0$, allow $d=2^{k+2}r$.
Suppose along a sequence $X\to\infty$ the $1$-bounded
function $V$ satisfies \eqref{eq:support}, vanishes off
$m\sim M$ and obeys
\begin{equation}\label{eq:input}
 |\Lambda_{\mathbf s}(V)|\ge X^{-r\eps-o(1)},\qquad
       \mathcal E_{d+1}(V)=o(|\Lambda_{\mathbf s}(V)|^2).
\end{equation}
There is a $1$-bounded $W$, vanishing off the same range
and satisfying \eqref{eq:support} with $2C$, such that
\begin{equation}\label{eq:output}
 |\Lambda_{\mathbf s}(W)|\ge X^{-2r\eps-o(1)},\qquad
 \E_m\max_{\xi\in\F_p}|\wh W_m(\xi)|^2=o(X^{-2a\eps}).
\end{equation}
\end{prop}

\begin{proof}
\emph{One frequency in each row.}
For each $m\sim M$ choose $f(m)$ maximizing
$|\wh Z_m(\xi)|$ subject to
\[
  \norm{m\xi/p-b}\le2w,\qquad \xi\notin\cR(D).
\]
Leave the function undefined on empty rows and elsewhere.
At each selected row let $S_m(x)$ be $e_p(f(m)x)$ times
a unit scalar making its inner product with $Z_m$ nonnegative.
Set the other rows equal to zero. The average of the row
maxima, counting empty rows as zero, is $\langle S,Z\rangle$.
By \eqref{eq:dual},
\[
    |\langle S,Z\rangle|^{2^k}\le\B_{\mathbf s}(S)
                                    \ll_{\ell,k}p_k(f).
\]
Indeed, averaging over $x$ forces the alternating relation,
and each first-coordinate step has density $O_\ell(1)$
with respect to uniform measure on $H$. If the average
of the maxima were $\gg X^{-2a\eps}$ along a subsequence,
Lemma~\ref{lem:graph} with \eqref{eq:graphcost} would
give $f(m)\in\cR(D)$ for some $m$. Hence the average is
$o(X^{-2a\eps})$.

\emph{Removing the rational arcs.}
On $m\sim M$ set
$\wh U_m(\xi)=P_m(\xi/p)\wh Z_m(\xi)$, with $P_m$ as
in Lemma~\ref{lem:cut}. Elsewhere put $U=0$. We claim
\begin{equation}\label{eq:inner}
             \langle V,U\rangle=\langle V,Z\rangle+o(|\Lambda_{\mathbf s}(V)|).
\end{equation}
The factor $\phi_w$ is one on the support of $\wh V_m$.
When $d=D$, all the removed frequencies lie in $\cR(d+1)$.
Thus \eqref{eq:inner} follows by Parseval and Cauchy's
inequality from \eqref{eq:input} and $\|Z\|_2\le1$.

For the other choice, $b=0$ and $d=2^{k+2}r\le D$.
First consider the removed fractions with $q\le X^{d\eps}$.
Although the bump has width $v$, on the support of
$\wh V_m$ we have $q\mid m$ and $2mv=o(1)$, whence
\[
             \norm{\xi/p-a/q}\le w/m\le X^{(d+1)\eps}/(MN)
\]
for large $X$. So the same argument applies to these
fractions. For the rest put
\[
 \wh S_m(\xi)=\big(P_{m,Q}(\xi/p)-P_{m,X^{d\eps}}(\xi/p)\big)
                   \wh Z_m(\xi)
\]
on the supported rows and zero elsewhere.
By Lemma~\ref{lem:cut}, $\|S\|_\infty\le X^{o(1)}$.
The multiplier lies in $[0,1]$, so that
$\langle S,Z\rangle\ge\|S\|_2^2$. By \eqref{eq:dual}
and Lemma~\ref{lem:packet},
\[
   \|S\|_2^{2^{k+1}}\le\B_{\mathbf s}(S)\le X^{-d\eps+o(1)} .
\]
Thus $|\langle V,S\rangle|\le X^{-2r\eps+o(1)}=o(|\Lambda_{\mathbf s}(V)|)$,
which proves \eqref{eq:inner} in this case too.

\emph{Normalization.}
We have $\|U\|_2\ge X^{-r\eps-o(1)}$ by \eqref{eq:inner}.
Again the multiplier lies in $[0,1]$, and hence
$\langle U,Z\rangle\ge\|U\|_2^2$. Divide $U$ by
$\max(1,\|U\|_\infty)=X^{o(1)}$ using Lemma~\ref{lem:cut}.
This gives the first assertion of \eqref{eq:output}.
The multiplier vanishes on $\cR(D)$ and outside the
doubled window. The second assertion follows from the
bound for the row maxima at the start of the proof,
since each Fourier coefficient of $Z_m$ has modulus
at most one.
\end{proof}

\section{Iteration and the cost of the estimate}\label{sec:descent}

Apply the operation of Lemma~\ref{lem:three} to the
\emph{first} group. Put its three copies at the front of the
list, so the first copy is processed in full before the next
one. For instance, starting at size three the first steps
on the group sizes are
\[
  (3)\longrightarrow(2,2,2)\longrightarrow(1,1,1,2,2)
     \longrightarrow(1,1,2,2)\longrightarrow(1,2,2)
     \longrightarrow(2,2).
\]
Each arrow uses one horizontal difference. The number of
directions may increase, but the size of the group being
replaced decreases by one in each of its children.

\subsect{One step}
At a nonempty list let $k$ be its total size and $s$ its
first group size. Put $k'=k-s+3(s-1)$ and, given a cost
$r\ge1$, put
\begin{equation}\label{eq:recur}
 r'=\begin{cases}
  2^{4s}r &(s\ge2),\\
  4r &(s=1),
 \end{cases}\quad
 H'=\begin{cases}
  1+2^{k'+2}r' & (k'>0),\\
  1 & (k'=0),
 \end{cases}
 \qquad a=4(H'+r'+1).
\end{equation}
Use these choices in \eqref{eq:graphcost}. The letter $H'$
is an exponent for a set of frequencies.

\begin{lem}\label{lem:step}
Assume the hypotheses of Proposition~\ref{prop:dual} with
\eqref{eq:recur}. If $k'>0$, the new list admits a mixed
box and a $1$-bounded $V'$ supported on $m\sim M$ satisfying
\eqref{eq:support} with centre zero and constant $4C$, with
\[
 |\Lambda'_{\mathbf s'}(V')|\ge X^{-r'\eps-o(1)},\qquad
            \mathcal E_{H'}(V')\le X^{-3r'\eps}.
\]
If $k'=0$, the hypotheses are impossible for all sufficiently
large $X$ along the given sequence.
\end{lem}

\begin{proof}
Choose $W$ by Proposition~\ref{prop:dual} and use
Lemma~\ref{lem:three}. Since $r'\eps<\gamma/2$ by
\eqref{eq:graphcost} and $L\eps\le\gamma\beta_k$,
the terms $R^{-2}$ in \eqref{eq:three} and $R^{-1}$ in
\eqref{eq:single} are negligible. We get
\begin{equation}\label{eq:meancorr}
 \E_{|y|\le8MR}|\Lambda'_{\mathbf s',y}(\Delta_y W)|
              \ge X^{-r'\eps-o(1)} .
\end{equation}
Indeed, for $s\ge2$ the cost is $2r\cdot 2^{4s-2}\cdot 2$,
and for $s=1$ it is $2r\cdot 2$.
For any $\xi\in\F_p$,
\begin{equation}\label{eq:dy}
 \wh{(\Delta_y W)}_m(\xi)=
  \sum_{\alpha\in\F_p}\wh W_m(\alpha)
              \ov{\wh W_m(\alpha-\xi)}e_p(\alpha y).
\end{equation}
The two frequencies in each term have the same window
centre, giving the asserted support for the difference.

We record the short large-sieve calculation used in
\cite[(3.32)--(3.34)]{Pei}, here for unit step. For
coefficients $c_\alpha$ supported in
$\norm{m\alpha/p-b}\le2CX^\eps/N$, we have
\begin{equation}\label{eq:sieve}
 \E_{|y|\le8MR}\abs{\sum_\alpha c_\alpha e_p(\alpha y)}^2
       \ll X^{3\eps}\log(2M)\sum_\alpha|c_\alpha|^2 .
\end{equation}
The points $\alpha/p$ are within $2CX^\eps/(mN)$ of
$(b+i)/m$, $i\bmod m$. Each cluster contains
$O(1+pX^\eps/(MN))=O(X^{3\eps})$ points. For two distinct
centres at circular distance $h/m$ the corresponding
geometric average has modulus $O(1/h)$, since the averaging
interval has length at least $M$ and the cluster radii
are $o(1/m)$. Within a cluster use one. The row sum bound
for this matrix of moduli gives \eqref{eq:sieve}.

For \eqref{eq:dy} the sum of squares of the coefficients
is at most $\max_\alpha|\wh W_m(\alpha)|^2$ by Parseval.
Hence by \eqref{eq:output} and \eqref{eq:rsize},
\[
 \E_{|y|\le8MR}\mathcal E_{H'}(\Delta_y W)
      \ll X^{(3H'+6-2a)\eps}=o(X^{-8r'\eps}).
\]
The proportion of $y$ with mass exceeding $X^{-3r'\eps}$
is $o(X^{-5r'\eps})$. Every correlation in \eqref{eq:meancorr}
has modulus at most one. Among the remaining $y$ there
is one with correlation of modulus at least $X^{-r'\eps-o(1)}$.
Take $V'=\Delta_y W$. In the empty case, the correlation is
$\E_{m}\wh V'_m(0)$. Its square in modulus is at most
$\mathcal E_1(V')$ by Cauchy's inequality, a contradiction.
\end{proof}

\subsect{Counting all steps}
Start with one group of length $\ell=2^j$ and $r=2^\ell$.
At every step use \eqref{eq:recur}, replacing $r$ by $r'$.
Take $d=D$ for the first list, and $d=2^{k+2}r$ for all
later lists. The output $H'$ of a nonterminal step is then
exactly $d+1$ for the next one.

\begin{lem}\label{lem:budget}
Let $D_*$ be $D$ at the first step. If
$0<\eps\le\gamma/A_j$ with \eqref{eq:cost}, then
\eqref{eq:tiny} and $L\eps\le\gamma\beta_k$ hold at every
step. Moreover
\begin{equation}\label{eq:budget}
              3(D_*+1)+2\cdot 2^\ell+5\le A_j .
\end{equation}
\end{lem}

\begin{proof}
There are $3^{\ell-1}$ steps on groups of size one.
The sum of the sizes of all selected groups starting with
size $\ell$ is $v_\ell$ with $v_0=0$ and
\[
 v_\ell=\ell+3v_{\ell-1}=\frac{3^{\ell+1}-2\ell-3}4 .
\]
Thus the logarithm to base two of the final $r'$ is
\[
  \ell+4v_\ell-2\cdot3^{\ell-1}=7\cdot3^{\ell-1}-\ell-3 .
\]
The total size at the start of any step is at most
$h=1+\ell(\ell-1)$. Indeed the first copy has at most
two waiting copies of size $\ell-1$, giving the bound
inductively from $h_1=1$ by $h_\ell=h_{\ell-1}+2(\ell-1)$.
This gives $h_{32}=993$. Intermediate lists inside the two
separations are not used in the graph lemma.

Write $\lg=\log_2$. We have
$\beta_k^{-1}=8k^2$, $D\le 3kL$ and
$\lg u\le\lg r'+2h+8$ by \eqref{eq:recur}.
Since $k\le h$, we have $n_k-k\le h^2+h$. Thus
\eqref{eq:graphpar} gives $\lg G_k\le(h^2+h)\lg(h+2)$.

All costs in the statement are covered by
\[
              A'=2^{h+7}(h+1)^2\max L,
\]
where the maximum is over the steps. In fact $A'$ exceeds
each $\beta_k^{-1}L$ and $2(2^k+10)(D+1)$, and
$L\ge r$ at the initial step. Using $\lg L\le 1+\lg u+\lg G_k$,
we obtain
\begin{align*}
 \lg A'&\le 7\cdot3^{\ell-1}+3h+16+2\lg(h+1)
                   +(h^2+h)\lg(h+2)\\
       &\le 7\cdot3^{\ell-1}+8\ell^5 .
\end{align*}
Indeed $h\le\ell^2$, $\lg(h+2)\le2\ell$ and
$3\ell^2+16+4\ell\le4\ell^5$ for $\ell\ge2$.
This proves $A'\le A_j$.
\end{proof}

\section{Concentration in a moving window}\label{sec:concentration}

We can now give the strengthened form of
\cite[Proposition~3.1]{Pei}. The window at row $m$ is
specified by $m\xi/p$ whereas the set of rational frequencies
in the conclusion does not depend on $m$.

\begin{prop}\label{prop:conc}
Let $\ell=2^j$ with $j\ge1$ and assume \eqref{eq:range}
with $0<\eps\le\gamma/A_j$. Put $P=2^\ell$ and $D_*$ as
in Lemma~\ref{lem:budget}. Let $V$ be $1$-bounded, vanish
off $m\sim M$ and satisfy \eqref{eq:support}. If for some
$1$-bounded functions $g_i$ on $\F_p$ and slopes $\theta_i$
in $\F_p$,
\begin{equation}\label{eq:corrapp}
   \abs{\E_{(m,x)\in K}V_m(x)\prod_{i=1}^{\ell}g_i(x+\theta_i m)}
                              \gg X^{-\eps},
\end{equation}
then
\begin{equation}\label{eq:conc}
                     \mathcal E_{D_*+1}(V)\gg X^{-2P\eps}.
\end{equation}
The implied constant may depend on the lower bound in
\eqref{eq:corrapp}, on $C$ and on the fixed parameters.
\end{prop}

\begin{proof}
We first recall the reduction of Pei \cite[(3.9)]{Pei}.
For every $1\le n\le R$, Parseval gives
\[
  \|V_m(\,\cdot+nm)-e(nb)V_m\|_2\ll CX^\eps R/N=o(X^{-\eps}),
\]
by \eqref{eq:range} and $\gamma\le 1/2$. Translating $x$
by $nm$ in \eqref{eq:corrapp} shows that the same lower bound
holds with $\theta_i+n$ in place of each $\theta_i$.

For a fixed $n$, average the integrand over translations
of the base by elements of $A(\theta_1,n)$. The first
factor $g_1$ is constant along these translations on the
relevant range. Apply Cauchy's inequality to remove it
and open the square. This gives a product over a pair of
vertices, separated by the difference of two independent
samples of that entry. Repeat in order for the remaining
slopes, applying Cauchy's inequality also in the increments
already chosen. At each step all translated copies of
the factor being removed are invariant under the new
translations. There is no wrap in the first coordinate
on the support of the copies of $V$, since all shifts
together have size at most $2\ell T<M/2$. Thus the
$2^\ell$-th power of the correlation is bounded by the
box of $V$ at these slopes. Averaging over $n$ gives
\[
                      \B_{(\ell)}(V)\gg X^{-P\eps}.
\]

If \eqref{eq:conc} fails, take a sequence along which
$\mathcal E_{D_*+1}(V)=o(X^{-2P\eps})$. We may take the
initial nonzero vertex functions in \eqref{eq:mixedapp} to
be the corresponding copies of $V$ or $\ov V$. Apply
Lemma~\ref{lem:step} in the order of Lemma~\ref{lem:budget}.
Every subsequent centre is zero, so the smaller choice of
$d$ is available. The mass bound at each step implies the
little-oh assumption in \eqref{eq:input} at the next.
All window constants remain bounded in terms of the fixed
parameters since there are $(3^\ell-1)/2$ steps. The last step
gives the contradiction.
\end{proof}

The exponent of the rational mass in \eqref{eq:conc}
comes from the initial $\ell$ directions. The size of the
tested set of frequencies is controlled separately by
\eqref{eq:budget}. We need both facts to pass to products.

\section{From concentration to the bilinear estimate}\label{sec:products}

We give Pei's argument \cite[\S4, in particular
Lemma~4.1]{Pei} with the new parameters. The point is
that any frequency fixed in advance has a better saving
than the one we ask for in a window that moves with $m$.

For related product increments see Peluse and Prendiville
\cite[Lemma~5.3]{PelPre} and Grimmelt and Ter\"av\"ainen
\cite[Corollary~3.6]{GrTeLinear}. In the latter result
the products $b_i h_i$ are averaged over independent $b_i$.
Here \emph{the same} $m$ occurs in all the increments
$a_i m h_i$, as well as in the frequency window.

\subsect{Iterated differences}
Let $\cH_N=[-2N,2N]\cap\Z$. For $g:\F_p\to\mathbb C$
put $\Delta_t g(x)=g(x+t)\ov{g(x)}$.
Fix $a_1,\ldots,a_j\in\F_p^\times$. For $m\sim M$
and $h\in\cH_N^j$ set
\[
            g_i=\Delta_{a_i mh_i}\cdots\Delta_{a_1mh_1}g,
              \qquad 1\le i\le j,\qquad g_0=g.
\]
\begin{lem}\label{lem:spread}
Suppose $|g|\le1$, $\norm g_{\Gowers^{j+1}(\F_p)}\le X^{-c}$,
and \eqref{eq:range} holds with $\eps=\eps_j$ in
\eqref{eq:eps}. For $1\le B\le X^{\eps_j}$ and arbitrary
$b_h\in\T$ independent of $m$,
\begin{equation}\label{eq:spread}
 \E_{m\sim M,\,h\in\cH_N^j}
  \sum_{\norm{m\xi/p-b_h}\le B/N}|\wh g_j(\xi)|^2
                      \ll_{j,\gamma,c} X^{-\eps_j}.
\end{equation}
\end{lem}

\begin{proof}
We induct on $j$, first establishing
\begin{equation}\label{eq:point}
       \sup_{\xi\in\F_p}\E_{m,h}|\wh g_j(\xi)|^2
                               \ll X^{-\eps_{j-1}} .
\end{equation}
For $j=1$ the term $h_1=0$ costs $O(1/N)$. Otherwise
$a_1mh_1=y$ in $\F_p$ has $O((1+X/p)X^{o(1)})$ pairs
per $y$, by counting possible integer products and then
their divisors. By Fourier expansion and Cauchy's inequality,
\[
 \E_y|\wh{\Delta_y g}(\xi)|^2
 =\sum_\alpha|\wh g(\alpha)|^2|\wh g(\alpha-\xi)|^2
 \le\norm g_{\Gowers^2}^4.
\]
Hence the bound is
$O(1/N+X^{2\eps_1-4c+o(1)})\ll X^{-\eps_0}$.

For $j\ge2$ write $h'=(h_1,\ldots,h_{j-1})$. Differences
commute, so Fourier inversion gives
\[
 |\wh g_j(\xi)|^2
   =\E_y e_p(-\xi y)\sum_\alpha
        |\wh{\Delta_y g_{j-1}}(\alpha)|^2e_p(a_jmh_j\alpha).
\]
Average first over $h_j$ and put $B'=X^{\eps_{j-1}}$.
By a geometric sum and Parseval,
\begin{align*}
 \E_{m,h}|\wh g_j(\xi)|^2
 &\ll (B')^{-1}
   +\E_{y,m,h'}\sum_{\norm{ma_j\alpha/p}\le B'/N}
                   |\wh{\Delta_y g_{j-1}}(\alpha)|^2 .
\end{align*}
The identity $\E_y\norm{\Delta_y g}_{U^j}^{2^j}
=\norm g_{\Gowers^{j+1}}^{2^{j+1}}$ shows that
$\norm{\Delta_y g}_{U^j}>X^{-c}$ for at most a proportion
$X^{-2^jc}$ of the $y$. For the others apply the induction
hypothesis to $(\Delta_y g)(a_j\,\cdot)$ with parameters
$a_i/a_j$ for $i<j$, centre zero, and frequency $a_j\alpha$.
The range with $\eps_{j-1}$ follows from the one with
$\eps_j$. Parseval for the exceptional $y$ proves
\eqref{eq:point}.

Now use $P,D_*$ of Proposition~\ref{prop:conc} with
$\ell=2^j$. By \eqref{eq:rsize}, \eqref{eq:point} and
\eqref{eq:budget},
\begin{equation}\label{eq:pointsum}
 \E_{m,h}\sum_{\xi\in\cR(D_*+1)}|\wh g_j(\xi)|^2
       \ll X^{(3(D_*+1)+2)\eps_j-\eps_{j-1}}
       \le X^{-(2P+3)\eps_j}.
\end{equation}
Fix $h$ for which the average over $m$ in \eqref{eq:spread}
is at least $X^{-\eps_j}$. For every $m\sim M$ put
\[
 \wh V_m(\xi)=
       (1-\norm{m\xi/p-b_h}/w)_+\wh g_j(\xi),\qquad w=2B/N,
\]
with $V$ zero off $m\sim M$. The triangle is the normalized
autocorrelation on the circle of the interval $[0,w]$,
for large $X$. Its Fourier coefficients are nonnegative
and sum to one. The multiplier thus acts by a sum of
translations with coefficients of total modulus one, so
$|V|\le1$. By Parseval the correlation
$\E_{m,x} V_m(x)\ov{g_j(x)}$ on $K$ is
$\gg X^{-\eps_j}$. The factor $\ov{g_j(x)}$ is a product of
$\ell$ copies of $g$ or $\ov g$ at the arguments
$x+m\sum_{i\in I}a_i h_i$. We may apply
Proposition~\ref{prop:conc} even if some slopes coincide.
This forces mass $\gg X^{-2P\eps_j}$ on the left of
\eqref{eq:pointsum} for this $h$ before averaging over $h$.
Such $h$ have proportion $O(X^{-3\eps_j})$. The row sum
in \eqref{eq:spread} is at most one by Parseval. The
remaining $h$ already have the desired bound.
\end{proof}

\subsect{Removing the two weights}
\begin{proof}[Proof of Theorem~\ref{th:bil}]
Relabel so that $\norm{f_s}_{\Gowers^{s-1}}\le X^{-c}$.
Let $S$ denote the expression inside the absolute value
in \eqref{eq:bil}. For $0\le j\le s-2$, $h\in\cH_N^j$,
set $I=(N,2N]\cap\Z$ and put
\begin{align*}
 I_h&=\bigcap_{\omega\in\{0,1\}^j}(I-\omega\cdot h),\\
 F_{i,m,h}&=\Delta_{(c_i-c_j)mh_j}\cdots
           \Delta_{(c_i-c_1)mh_1}f_i\qquad(i>j),\\
 B_{m,h}(n)&=\E_x\prod_{i>j} F_{i,m,h}(x+c_i mn),\\
 V_j&=\frac1{M^2 N^{j+1}}\sum_h\sum_{m,m'\sim M}
       \abs{\sum_{n\in I_h}B_{m,h}(n)\ov{B_{m',h}(n)}} .
\end{align*}
The empty string of differences gives $F_{i,m,\varnothing}=f_i$.
Cauchy's inequality in $n$ removes $\beta_n$ and gives
$|S|^2\ll V_0$ on expanding and taking absolute values.

For $j<s-2$ absorb the absolute value in $V_j$ in a phase
depending on $h,m,m'$ alone. Translate $x$ by $-c_{j+1}mn$ and likewise
$x'$ for $m'$. The two factors of index $j+1$ now do
not depend on $n$. Remove them by Cauchy's inequality
in $h,m,m',x,x'$, using $|\cH_N|^j\ll_s N^j$.
The phase disappears. Opening the square in $n$ introduces
$n+h_{j+1},n$ in $I_h$. The new interval is $I_{(h,h_{j+1})}$
and each surviving factor is differenced by
$(c_i-c_{j+1})mh_{j+1}$ or its counterpart for $m'$.
Undo the translations in $x,x'$ and take absolute values
after summing in $n$. This proves $V_j^2\ll_s V_{j+1}$,
and consequently $|S|^{2^{s-1}}\ll_s V_{s-2}$.

At $j=s-2$ let $d=c_s-c_{s-1}$, and for fixed $h$ put
$b_m(\xi)=\wh F_{s-1,m,h}(-\xi)\wh F_{s,m,h}(\xi)$.
Then
\[
 B_{m,h}(n)=\sum_\xi b_m(\xi)e_p(dm\xi n),\qquad
                   \sum_\xi|b_m(\xi)|\le1 .
\]
In $V_{s-2}$ use the geometric sum on $I_h$. Pairs with
$\norm{d(m\xi-m'\xi')/p}>X^\eps/N$ cost $O_s(X^{-\eps})$.
For the remainder, replace $dm'\xi'/p$ by an arbitrary
centre, sum the absolute coefficients on the primed side,
and apply Cauchy's inequality to the unprimed coefficients.
This gives
\begin{align*}
 V_{s-2}
 &\ll_s X^{-\eps}
    +\left(\E_h\max_{b\in\T}\E_{m\sim M}
       \sum_{\norm{dm\xi/p-b}\le X^\eps/N}
             |\wh F_{s,m,h}(\xi)|^2\right)^{1/2}.
\end{align*}
A maximizing centre exists for each $h$, since there
are only finitely many subsums. In Lemma~\ref{lem:spread}
use $g=f_s(d\,\cdot)$ and $a_i=(c_s-c_i)/d$ for $i\le s-2$.
All are admissible, dilation preserves the norm, and
$F_{s,m,h}(d\,\cdot)$ has Fourier coefficient
$\wh F_{s,m,h}(\xi)$ at $d\xi$. Thus $V_{s-2}\ll X^{-\eps/2}$,
which proves \eqref{eq:bil}.
\end{proof}

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced bilinear
sums in a fixed residue class beyond the square-root level,
without restrictions on the factorization of the modulus,
and for pointing out the significance of the case of products
of primes. I also thank him for finding and correcting the
multiplicity error in the amplification argument
\cite[Lemma~4.3]{LiFixed} and for his quantitative analysis
of the argument. I am indebted to Zhaochen Pei for the
bilinear uniformity method, in particular the connection
between polynomial cubes and rational approximation.

\Needspace{12\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search,
programming and internal reviews. No part is claimed to have
been verified and understood by a human. The file
\texttt{Column.lean} checks selected algebraic steps in
Sections~\ref{sec:amplification} and~\ref{sec:bases}, the
combinatorial growth of cubes, the duality argument,
the descent to the base and several calculations of exponents.
In \texttt{Column.Cubes.graph} the integer lift, the count
of exceptional steps, the two primitives, a decomposition of
their difference into short kernel elements and the size
bounds are hypotheses. The alternating sum used there is
$(-1)^{|A|}u_A$ in the notation of Appendix~\ref{sec:graphs}.
We use Lean 4.35.0 and Mathlib commit \texttt{56a005855ea1}.

The supplementary program \texttt{column-v3\_checks.py}
tests finite instances of the transformations, both expansions
of the model, the shifts, rational phases and primitives, and
recomputes the exponent. The analytic estimates and the prime
distribution theorem are outside the scope of both files.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{4pt}
\interlinepenalty=10000
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\raggedright

\bibitem{Arzeno}
L.~Arzeno, \emph{A double spectral large sieve for trilinear
Kloosterman fractions, unbalanced convolutions, and the twisted second
moment of $\zeta(\tfrac12+it)$ up to $T^{164/303}$}, version 1.1.0,
Zenodo, 2026. \doi{10.5281/zenodo.25544864}.

\bibitem{AzimiBF}
A.~Azimi, R.~B.~Bapat and M.~Farrokhi Derakhshandeh Ghouchan,
\emph{Moore--Penrose inverses of incidence matrices}.
\arp{2305.12929v1}.

\bibitem{BapatInc}
R.~B.~Bapat, \emph{Moore--Penrose inverse of set inclusion
matrices}, Linear Algebra Appl. \textbf{318} (2000), 35--44.
\doi{10.1016/S0024-3795(00)00123-3}.

\bibitem{BC}
S.~Bettin and V.~Chandee, \emph{Trilinear forms with Kloosterman
fractions}, Adv. Math. \textbf{328} (2018), 1234--1262.
\doi{10.1016/j.aim.2018.01.026}. Cited version \arp{1502.00769v1}.

\bibitem{Bomb}
E.~Bombieri, \emph{On the large sieve}, Mathematika \textbf{12}
(1965), 201--225. \doi{10.1112/S0025579300005313}.

\bibitem{BFI}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec, \emph{Primes in
arithmetic progressions to large moduli}, Acta Math.
\textbf{156} (1986), 203--251. \doi{10.1007/BF02399204}.

\bibitem{BFII}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec, \emph{Primes
in arithmetic progressions to large moduli. II}, Math. Ann.
\textbf{277} (1987), 361--393. \doi{10.1007/BF01458321}.

\bibitem{BFIII}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec, \emph{Primes
in arithmetic progressions to large moduli. III}, J. Amer.
Math. Soc. \textbf{2} (1989), 215--224.
\doi{10.1090/S0894-0347-1989-0976723-6}.

\bibitem{BFIcorr}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\emph{Some corrections to an old paper}. \arp{1903.01371v1}.

\bibitem{ClaudeI}
Claude Opus 5.5, \emph{Type-I3 estimates for general moduli
beyond $x^{1/2}$ with a fixed residue class}, 2026.
\href{https://runbolicarey.com/assets/ai4math/Claude_I3.pdf}
{Manuscript hosted by Runbo Li}, accessed 27 December 2026.

\bibitem{DFIfr}
W.~Duke, J.~Friedlander and H.~Iwaniec, \emph{Bilinear
forms with Kloosterman fractions}, Invent. Math.
\textbf{128} (1997), 23--43. \doi{10.1007/s002220050135}.

\bibitem{EH}
P.~D.~T.~A.~Elliott and H.~Halberstam,
\emph{A conjecture in prime number theory},
Symposia Mathematica \textbf{4} (1970), 59--72.
\href{https://zbmath.org/0238.10030}{Zbl 0238.10030}.

\bibitem{Filmus}
Y.~Filmus, \emph{An orthogonal basis for functions over a slice
of the Boolean hypercube}, Electron. J. Combin. \textbf{23}
(2016), no.~1, P1.23. \doi{10.37236/4567}.
Numbering of \arp{1406.0142v2}.

\bibitem{FR}
\'E.~Fouvry and M.~Radziwi\l\l, \emph{Level of distribution of
unbalanced convolutions}, Ann. Sci. \'Ec. Norm. Sup\'er. (4)
\textbf{55} (2022), 537--568. \doi{10.24033/asens.2501}.
Cited version \arp{1811.08672v1}.

\bibitem{FranklGraham}
P.~Frankl and R.~L.~Graham, \emph{Old and new proofs of the
Erd\H os--Ko--Rado theorem}, J. Sichuan Univ. Nat. Sci. Ed.
\textbf{26} (1989), special issue, 112--122.
\href{https://zbmath.org/0716.05039}{Zbl 0716.05039}.
Cited through \cite[Lemma~2.3]{Filmus}.

\bibitem{GrTeLinear}
L.~Grimmelt and J.~Ter\"av\"ainen,
\emph{Random linear configurations in dense sets and primes},
\arp{2607.28091v1}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{KC}
C.~Karalis and R.~Cleveland, \emph{One residue class for almost
all moduli up to $x^{1-\varepsilon}$, and the prime factors of
$N-p$}, version 2, 2026. \doi{10.5281/zenodo.24891561}.

\bibitem{KKL}
N.~Kravitz, B.~Kuca and J.~Leng,
\emph{Quantitative concatenation for polynomial box norms},
Adv. Math. \textbf{489} (2026), 110820.
\doi{10.1016/j.aim.2026.110820}. Numbering of \arp{2407.08636v3}.

\bibitem{Kuca}
B.~Kuca, \emph{Multidimensional polynomial patterns over finite
fields: bounds, counting estimates and Gowers norm control},
Adv. Math. \textbf{448} (2024), 109700.
\doi{10.1016/j.aim.2024.109700}. Numbering of \arp{2304.10793v2}.

\bibitem{LiWithdrawn}
R.~Li, \emph{Bombieri--Vinogradov up to $0.50025$ with fixed
residue classes}, withdrawn preprint, \hc{2612.05578v1}.

\bibitem{LiFixed}
R.~Li, \emph{Bombieri--Vinogradov up to $1/2+2^{-2^{319}}$
with fixed residue classes}, \hc{2612.09014v1}.

\bibitem{LiMulti}
R.~Li, \emph{Primes in arithmetic progressions to large moduli
with multilinear weights}. \arp{2611.29075v2}. See also
\href{https://hexagonmath.org/2612.01824v1}{Hexagon
2612.01824v1}.

\bibitem{LN}
R.~Lidl and H.~Niederreiter,
\emph{Finite Fields}, second edition,
Encyclopedia of Mathematics and its Applications \textbf{20},
Cambridge University Press, Cambridge, 1997.
\href{https://doi.org/10.1017/CBO9780511525926}{DOI 10.1017/CBO9780511525926}.

\bibitem{MayI}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli I: Fixed residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1542. \doi{10.1090/memo/1542}.
Cited version \arp{2006.06572v2}.

\bibitem{Myung}
W.~Myung, \emph{Primes in arithmetic progressions to large moduli
beyond $21/40$ (fixed residue) and beyond $1/2$ with uniform
residue classes}, version 1.0.1, 2026. \doi{10.5281/zenodo.24753126}.

\bibitem{PascadiFractions}
A.~Pascadi, \emph{Sums of Kloosterman fractions and applications}.
\arp{2611.34917v1}.

\bibitem{Pei}
Z.~Pei, \emph{Higher Gowers Uniformity of the Primes with Power
Savings}, \hc{2612.08435v1}.

\bibitem{PelPre}
S.~Peluse and S.~Prendiville,
\emph{Quantitative bounds in the nonlinear Roth theorem},
Invent. Math. \textbf{238} (2024), 865--903.
\doi{10.1007/s00222-024-01293-x}. Numbering of \arp{1903.02592v2}.

\bibitem{Polymath}
D.~H.~J.~Polymath, \emph{New equidistribution estimates of
Zhang type}, Algebra Number Theory \textbf{8} (2014),
2067--2199. \doi{10.2140/ant.2014.8.2067}.
Cited version \arp{1402.0811v3}.

\bibitem{Levels}
B.~Pouly, \emph{A large sieve for differences of products and triple
convolutions in arithmetic progressions}. Zenodo, 2026.
\doi{10.5281/zenodo.25514796}.

\bibitem{Slopes}
B.~Pouly, \emph{Kloosterman fractions with a moving numerator
and balanced products in arithmetic progressions}. Zenodo,
2026. \doi{10.5281/zenodo.25498253}. Second version
\doi{10.5281/zenodo.25505581}.

\bibitem{Stepwise}
B.~Pouly, \emph{Kloosterman fractions with shifted weights
and products of two primes}, 2026. \doi{10.5281/zenodo.25673583}.

\bibitem{Tables}
B.~Pouly, \emph{Periodic weights on balanced products beyond
the square root}. Zenodo, 2026.
\doi{10.5281/zenodo.25505835}.

\bibitem{QuotientLaw}
B.~Pouly, \emph{Prime counts in a fixed residue class and the
factorization of the quotient}. Zenodo, 2026.
\doi{10.5281/zenodo.25522634}.

\bibitem{Profiles}
B.~Pouly, \emph{Prime counts just beyond the square root and
a cubic bound for the mean absolute error}. Zenodo, 2026.
\doi{10.5281/zenodo.25507699}.

\bibitem{Shears}
B.~Pouly, \emph{Three shifts in a bilinear Gowers estimate and
primes in a fixed residue class}, 2026.
\doi{10.5281/zenodo.25681557}. \hc{2612.09195v1}.

\bibitem{TaoZiegler}
T.~Tao and T.~Ziegler, \emph{Concatenation theorems for
anti-Gowers-uniform functions and Host--Kra characteristic
factors}, Discrete Anal. (2016), Paper 13.
\doi{10.19086/da.850}.

\bibitem{Thrubwell}
N.~Thrubwell, \emph{Determinant equations in primes},
\hc{2612.03390v1}.

\bibitem{Vino}
A.~I.~Vinogradov, \emph{On the density conjecture for
Dirichlet $L$-series}, Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{29} (1965), 903--934. English translation, Amer.
Math. Soc. Transl. (2) \textbf{82} (1969), 9--46.
\doi{10.1090/trans2/082/02}.

\bibitem{Zhang}
Y.~Zhang, \emph{Bounded gaps between primes}, Ann. of Math.
(2) \textbf{179} (2014), 1121--1174.
\doi{10.4007/annals.2014.179.3.7}.
\end{thebibliography}
\end{document}